\documentclass[11pt,twoside]{article}
\newcommand{\AuthorNames}{Caihua Luo and Yilin Zeng}
\newcommand{\AuthorAddress}{}
\newcommand{\AuthorEmail}{}
\newcommand{\AuthorFunding}{}
\newcommand{\AuthorInterests}{}
\newcommand{\AuthorReview}{}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,textwidth=148mm,textheight=226mm,headheight=15pt,headsep=6mm,footskip=11mm,centering]{geometry}
\usepackage{microtype,booktabs,needspace,enumitem,fancyhdr}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdfauthor={\AuthorNames},pdftitle={The projective dimension of the Weil representation on matrices}}
\setlist[enumerate]{label=\textup{(\roman*)},noitemsep,topsep=3pt,leftmargin=2em}
\newcommand{\keep}{\Needspace{8\baselineskip}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{exmp}[thm]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\U}{\mathsf U}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Ho}{\mathcal H^0}
\newcommand{\J}{\mathcal J}

\newcommand{\Id}{\operatorname{id}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Trd}{\operatorname{Trd}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\cc}{\operatorname{ct}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\cind}{\operatorname{c\!-Ind}}
\newcommand{\bo}{\boxtimes}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\pr}{\mathfrak p_D}
\newcommand{\oo}{\mathfrak o_D}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\chf}{\operatorname{ch}}
\newcommand{\ty}{\mathcal C}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The projective dimension of the Weil\\[3pt] representation on matrices\par}
\ifx\AuthorNames\empty\else\medskip{\large\scshape\AuthorNames\par}\fi
\ifx\AuthorAddress\empty\else\smallskip{\small\itshape\AuthorAddress\par}\fi
\ifx\AuthorEmail\empty\else{\small\texttt{\AuthorEmail}\par}\fi
\end{center}
\begin{abstract}
For a central division algebra $D$ over a $p$-adic field, the Weil
representation on $M_{n,m}(D)$ has $\GL_n(D)$-projective dimension
$\max\{i\in\Z_{\ge0}:i(i+m-n+1)\le n\}$. We compute the projective
dimension at each compact open level of $\GL_m(D)$ and determine
the Bernstein blocks in each degree. If $a(a+m-n+1)=n$ for an
integer $a>0$, the top derived lift is a Speh multiplicity functor
tensored with a Speh representation.
\end{abstract}
\noindent{\small\textit{Keywords:} Weil representation, derived theta lifting,
projective dimension, affine Hecke algebras, Speh representations.
\par}

\section{Introduction}\label{intro}
Let $D$ be a central division algebra over a finite extension
$F/\mathbb Q_p$, with $[D:F]=f^2$. Write $\oo$ for its maximal order,
$\pr=\varpi_D\oo$ for the maximal ideal and $q_F$ for the residue
cardinality of $F$. Put $G_n=\GL_n(D)$, $H_m=\GL_m(D)$ and
\[
 \alpha=|\Nrd|_F,\qquad \nu=\alpha^f,\qquad
 Q=|\oo/\pr|=q_F^f,\qquad \nu(\varpi_D)=Q^{-1}.
\]
We use smooth complex representations and allow $G_0=H_0=1$.
On $\Sc(M_{n,m}(D))=C_c^\infty(M_{n,m}(D))$ we take the
unitary normalisation of the type II Weil action
\begin{equation}\label{osc}
 ((g,h)\Phi)(x)=\nu(g)^{-m/2}\nu(h)^{n/2}\Phi(g^{-1}xh).
\end{equation}
Write $\omega=\omega_{n,m}$. The same character $\nu$ enters the Jacquet coordinates.
See \eqref{twists} for the convention of \cite[(1.4)]{Min}.

\subsection{Two questions on projective dimension}
In their 2017 paper Adams, Prasad and Savin \cite[Question 6.3]{APS} asked
whether the oscillator representation is projective on the member
of smaller or equal split rank. For type II pairs this means $n\le m$.
They also asked whether $\Ext^i_{G_n}(\omega,\pi)=0$ for $i>0$
and tempered irreducible $\pi$. Here $(-)_{\sm}$ denotes smooth
vectors under the other member of the pair.

For $D=F$, Xue \cite[\S2]{Xue} answered the projectivity question
negatively at $n=m=2$ in work first circulated in 2023. For the
trivial input, the full lift and the first smooth extension satisfy
\[
 [\Theta_{2,2}(\one_2)]=[\one_2]+[\St_2],\qquad
 \Ext^1_{G_2}(\omega_{2,2},\one_2)_{\sm}\simeq\St_2 .
\]
The brackets denote classes in the Grothendieck group of $H_2$.
For the extension calculation see
\cite[discussion preceding Theorem 1.7]{CL}.

Let $C_s=\GL_s(\oo)$ and let $I_s$ be the inverse image of the upper
Borel modulo $\pr$. Fix a compact open subgroup $K$ of $H_m$.
For $D=F$ and $n,m\ge1$, Chen, Li, Long, Tang and Zou
\cite[Theorem 1.10, Proposition 6.2 and Corollary 6.3]{CL} proved
\[
 \begin{aligned}
 \pd_{G_n}\omega=0 &\iff m\ge 2n-1,\\
 \pd_{G_n}\omega^K&\le
 \left\lceil n-\frac{m+1}{2}\right\rceil
                  &&(n\le m\le 2n-2).
 \end{aligned}
\]
For $n\le4$ and $n\le m$ they obtained $\pd_{G_n}\omega^K\le1$.
For general $n\le m$ they ask \cite[Remark 6.4]{CL} whether
\[
 \pd_{G_n}\omega^K\stackrel{?}{\le}1,\qquad
 \pd_{G_n}\omega\stackrel{?}{=}\sup_K\pd_{G_n}\omega^K ,
\]
where $K$ ranges over the compact open subgroups of $H_m$.
The first inequality fails already for $n=m=6$,
\[
 \pd_{G_6}\omega_{6,6}^{I_6}=2,\qquad
 \pd_{G_6}\omega_{6,6}^{C_6}=0 .
\]
The second equality holds for every $D,n,m$. Put
\begin{equation}\label{integer}
 t=m-n,\qquad P(n,m)=\max\{i\in\Z_{\ge0}: i(i+t+1)\le n\}.
\end{equation}

\keep
\begin{thm}[Projective dimension]\label{dimension}
For all $n,m\ge0$ and all compact open $K\subseteq I_m$,
\begin{equation}\label{pdform}
  \pd_{G_n}\omega_{n,m}=\sup_{L\subseteq H_m}\pd_{G_n}\omega_{n,m}^L
    =\pd_{G_n}\omega_{n,m}^K=P(n,m),
\end{equation}
where $L$ ranges over compact open subgroups. In particular,
\[
 \pd_{G_n}\omega=0\ \Longleftrightarrow\ m\ge2n-1,\qquad
 P(n,n)=\left\lfloor\frac{\sqrt{4n+1}-1}{2}\right\rfloor .
\]
\end{thm}

\subsection{The highest derived lift}
For a smooth $G_n$-module $M$ put
\[
 \T_i^{n,m}(M)=H_i(G_n,\omega_{n,m}\otimes M)
\]
with diagonal $G_n$-action. Write $^\vee$ for the smooth dual and $^*$ for the algebraic dual.
The big theta lift is $\Theta_{n,m}(\pi)=\T_0^{n,m}(\pi^\vee)$.

Let $\times$ denote normalised upper induction and $\St_a$ the
Steinberg representation of $G_a$. For $a,b\ge1$, use the
Langlands quotient \cite{Sil,Tad}
\begin{equation}\label{spehdef}
 \U_{a,b}=\text{the unique simple quotient of }\;
 \nu^{(b-1)/2}\St_a\times\cdots\times\nu^{-(b-1)/2}\St_a
\end{equation}
with step $-1$. Here $\one_s$ denotes the trivial representation.
Thus $\U_{1,b}=\one_b$, $\U_{a,1}=\St_a$ and we set $\U_{a,0}=\one_0$.
By Lemma~\ref{identify}, the finite Hecke type of $\U_{a,b}$ is
$(b^a)$ for $b>0$.

For fixed $t$, call equality in \eqref{integer} at $a>0$ a \emph{jump}.
Equivalently,
\[
 a(a+t+1)=n
 \quad\Longleftrightarrow\quad
 (n,m)=(ab,(a+1)(b-1)),\qquad b=a+t+1 .
\]
Here $b\ge1$ since $m\ge0$. The case $b=1$ gives $m=0$.

\keep
\begin{thm}[The functor at a jump]\label{jump}
Let $n=ab$ and $m=(a+1)(b-1)$ with $a,b\ge1$.
Then $P(n,m)=a$ and, naturally in every smooth $G_n$-module $M$,
\begin{equation}\label{mainhom}
 \T_a^{n,m}(M)\simeq
       \Hom_{G_n}(\U_{a,b},M)\otimes\U_{a+1,b-1}.
\end{equation}
The isomorphism is unique up to a nonzero scalar.
It is induced by $f\otimes v\mapsto\T_a^{n,m}(f)v$ after identifying
$\T_a^{n,m}(\U_{a,b})$ with $\U_{a+1,b-1}$.
For every smooth $G_n$-module $X$,
\begin{equation}\label{mainext}
 \Ext^a_{G_n}(\omega_{n,m},X)_{\sm}
   \simeq(\U_{a,b}\otimes X)_{G_n}\otimes\U_{a+1,b-1}^\vee .
\end{equation}
For admissible $X$ the first factor is
$\Hom_{G_n}(\U_{a,b},X^\vee)^*$.
\end{thm}

For instance, \eqref{mainext} and Schur's lemma give
\[
 \Ext^2_{G_6}(\omega_{6,6},\U_{2,3})_{\sm}\simeq\U_{3,2}.
\]
The shape $(2,2,2)$ disappears in the Euler characteristic
(Example~\ref{squares}).

\subsection{Compact types}
Let $\R_s=C_c^\infty(H_s)$ with left translation. For an $H_m$-module
$Y$ and a partition $\lambda\vdash m$, write
\[
 \begin{aligned}
 \ty(Y)&=\{\tau\in\Irr C_m:\Hom_{C_m}(\tau,Y)\ne0\},\\
 [Y]_\lambda&=\Hom_{\Ho_m}([\lambda],Y^{I_m}),
                    &\Ho_m&=\Hh(C_m,I_m).
 \end{aligned}
\]
Here $[\lambda]$ is the simple finite Hecke module of shape $\lambda$.
For $i\ge0$ set
\begin{equation}\label{rect}
 \begin{aligned}
  w&=(i+t)_+,\qquad h=i+1,\qquad B_i=(w^h),\qquad r=hw,\\
  Z_i&=\begin{cases}
       \R_{m-r}\times\U_{h,w},&r\le m,\\
       0,&r>m .
      \end{cases}
 \end{aligned}
\end{equation}
Thus $B_i$ has $h$ rows of length $w$. We use
$x_+=\max(x,0)$ and $(0^h)=\varnothing$.

\keep
\begin{thm}[Compact types and levels]\label{types}
For every $i\ge0$, with $M$ ranging either over all smooth modules
or over $\Irr G_n$,
\begin{align}
 \bigcup_M\ty(\T_i^{n,m}(M))&=\ty(Z_i),\label{alltypes}\\
 \bigcup_M\{\lambda:[\T_i^{n,m}(M)]_\lambda\ne0\}
     &=\{\lambda\vdash m:B_i\subseteq\lambda\}.\label{shapes}
\end{align}
For fixed $\tau\in\Irr C_m$, the set $\{i:\tau\in\ty(Z_i)\}$ is an
initial interval, possibly empty. For every compact open $K\subseteq H_m$,
\begin{equation}\label{level}
             \pd_{G_n}\omega^K=\max\{i\ge0:Z_i^K\ne0\}.
\end{equation}
\end{thm}

Proposition~\ref{cosettest} computes \eqref{level} by counting
double cosets in a finite quotient of $C_m$. At a parahoric it
suffices to count boxes.

\keep
\begin{cor}[Parahorics]\label{para}
Let $K_{\mathbf d}$ be the inverse image in $C_m$ of a parabolic
of block sizes $\mathbf d=(d_1,\ldots,d_e)$ over $\oo/\pr$. Then
\begin{equation}\label{cap}
 \pd_{G_n}\omega^{K_{\mathbf d}}
 =\max\left\{i\ge0:\sum_{j=1}^e\min(d_j,w)\ge(i+1)w,\quad
                       w=(i+m-n)_+\right\}.
\end{equation}
In particular,
\[
     \min_K\pd_{G_n}\omega^K=\pd_{G_n}\omega^{C_m}=(n-m)_+ .
\]
\end{cor}

\subsection{One input per Bernstein block}
In the Bernstein decomposition \cite{Ber}, \cite[Theorem 7.14]{FP},
write $e_{\mathfrak s}$
for the projector to a block $\mathfrak s$ of $H_m$.
Let $d(\mathfrak s)$ count the unramified
$D^\times$-characters in its cuspidal support, with multiplicity.
This is an inertial invariant. The principal block $\mathfrak s_0$
has $d(\mathfrak s_0)=m$.

\keep
\begin{thm}[Block support]\label{simultaneous}
Fix $i\ge0$. Then
\begin{equation}\label{blocktest}
 e_{\mathfrak s}\T_i^{n,m}\ne0
 \quad\Longleftrightarrow\quad
 d(\mathfrak s)\ge r=(i+1)(i+m-n)_+ .
\end{equation}
Put $d=d(\mathfrak s)$ and $\ell=m-d$. The degrees of occurrence are
\[
 \begin{cases}
 \{0,\ldots,P(n-\ell,d)\},&\ell\le n,\\
 \varnothing,&\ell>n .
 \end{cases}
\]
Whenever $d\ge r$, there exists a simple input $M_{i,\mathfrak s}$
whose lift $W_{i,\mathfrak s}$ is simple, lies in $\mathfrak s$ and satisfies
\begin{equation}\label{blocktypes}
 \ty(W_{i,\mathfrak s})=
 \bigcup_{M\ \mathrm{smooth}}\ty(e_{\mathfrak s}\T_i^{n,m}(M)).
\end{equation}
\end{thm}

\keep
\begin{cor}[Simultaneous realisation]\label{globalinput}
Suppose $r\le m$. Put $(M_i,W_i)=(M_{i,\mathfrak s_0},W_{i,\mathfrak s_0})$.
Then
\[
 \begin{aligned}
 \{\lambda:[W_i]_\lambda\ne0\}&=\{\lambda\vdash m:B_i\subseteq\lambda\},\\
 W_i^{K_{\mathbf d}}\ne0&\iff\sum_j\min(d_j,w)\ge r .
 \end{aligned}
\]
For the full set of compact types,
\[
 \left(\exists M\in\Irr G_n:\ \ty(\T_i^{n,m}(M))=\ty(Z_i)\right)
       \quad\Longleftrightarrow\quad r=m .
\]
\end{cor}

\subsection{From the small lift to the derived functors}
\noindent\textit{The small lift.}
Weil's representation \cite{Weil} and Howe's theory of reductive
dual pairs \cite{Howe} lead to the matrix model for type II pairs
\cite[Chs.~II--III]{MVW}. Write $\Theta(\pi)=\Theta_{n,m}(\pi)$.
For $D=F$ and $m=n+1$, Watanabe \cite[pp.~521--523]{Wat}
constructed a lift of a generic representation using Whittaker
functions. M\'inguez \cite[pp.~718--719, Theorem 1 and Corollary 6.3]{Min}
records Howe's unpublished proof of bijectivity and gives the explicit
correspondence over $D$. In particular, if $\Theta(\pi)\ne0$,
its small lift $\theta(\pi)$ satisfies
\[
 \dim\Hom_{G_n\times H_m}(\omega,\pi\bo\sigma)
       =\one_{\{\sigma\simeq\theta(\pi)\}}
       \qquad(\pi\in\Irr G_n,\ \sigma\in\Irr H_m).
\]
The Jacquet filtration of Kudla \cite{Kud} enters in the form
of \cite[Proposition 3.2]{Min}. We compare normalisations in
\eqref{twists}. For $n,m>0$ and $\theta(\pi)\ne0$,
Wu \cite[Theorem 1.2]{Wu} proved the Jordan--H\"older multiplicity
formula $[\Theta(\pi):\theta(\pi)]=1$.

\medskip
\noindent\textit{The full lift and the boundary.}
Using the matrix zeta integrals of Godement and Jacquet \cite{GJ},
Fang, Sun and Xue \cite[Theorem 1.3 and Corollary 1.5]{FSX}
excluded contributions from singular matrices under the following
regularity condition for $m=n$,
\[
 \left.
 \begin{array}{c}
 L(s,\pi)\ \text{or}\ L(s,\pi^\vee)\\
 \text{is regular at }s=1/2
 \end{array}\right\}
 \quad\Longrightarrow\quad \Theta(\pi)\simeq\pi^\vee .
\]
The hypothesis holds for split generic $\pi$ \cite[Proposition 1.6]{FSX}.
For split pairs with $n=1$ see \cite[Theorem 1.1]{Xue18} and
\cite[Remark 1.5]{CL}. Using generalised semi-invariant
distributions \cite{HS}, Xue \cite{Xue} treated the exceptional
trivial input at $(2,2)$. He also determined all the other full
lifts at $(2,2)$ and proved irreducibility and temperedness for
tempered inputs at $(n,n+1)$ in the split case.

\medskip
\noindent\textit{Euler characteristics and individual degrees.}
For $D=F$, Adams, Prasad and Savin
\cite[Theorem 5.13 and Proposition 5.17]{APS} proved finite length
of $E^i(\pi)=\Ext^i_{G_n}(\omega,\pi)_{\sm}$ and computed
\[
 \sum_{i\ge0}(-1)^i[E^i(\pi)]=
 \begin{cases}
 [\pi\times\one_{m-n}]&n\le m,\\
 0&n>m .
 \end{cases}
\]
Here $E^0(\pi)\simeq\Theta(\pi)^\vee$ by \cite[Proposition 4.1]{APS}.
For $n\le m$ over $D$ see \cite[Lemma 4.1]{Dro}.
The alternating sum can miss a whole Hecke type. In
Proposition~\ref{twodeg} the same type occurs once in degrees
$a-1$ and $a$ and nowhere else.

For $D=F$, $t=m-n\ge0$ and $s_t=(1+t)/2$,
Chen, Li, Long, Tang and Zou \cite[Theorem 1.4]{CL} obtained
\[
 \begin{array}{c|c|c}
 \text{regular at }s_t & \Theta(\pi) & E^i(\pi),\ i>0 \\ \hline
 L(s,\pi) & \one_t\times\pi^\vee & 0\\
 L(s,\pi^\vee) & \pi^\vee\times\one_t & 0
 \end{array}
\]
They also treat characters when both functions have a pole
\cite[Theorem 1.7]{CL}. For tempered $\pi$ the vanishing concerns
the smooth part of $\Ext$ \cite[proof of Corollary 1.6]{CL}.

\medskip
\noindent\textit{Bernstein support.}
For split pairs Moss and Trias \cite[Theorems 1.1, 1.3 and 1.5]{MT}
used the rank filtration to compare the two Bernstein centres acting
on the matrix space. Their homomorphism from the centre on the larger
side to that on the smaller side is surjective. Over $\C$ the induced
closed immersion adds $t$ unramified characters when $t\ge0$, up to
the dual and unramified twists in their convention.
In degree zero \eqref{blocktest} reads $d(\mathfrak s)\ge t_+$.
For $t\ge0$ the additional requirement in degree $i$ is
\[
          (i+1)(i+t)-t=i(i+t+1)
\]
more unramified factors. Theorem~\ref{simultaneous} constructs one
simple input attaining every compact type allowed in the given block.

\medskip
\noindent\textit{Ladders and the functor at a jump.}
For $t\ge0$, the value at $\U_{a,b}$ already follows from
Droschl's formula for ladders
\cite[(4.4), (7.1)--(7.3) and Theorem 7.2]{Dro}.
Indeed, write the descending segments as $[B_j,A_j]$, with
\[
  2(B_j,A_j)=(a+b-2j,b-a+2-2j),\qquad 1\le j\le b .
\]
At a jump, $A_1=-B_b=(1+t)/2$ and $d_t=b-1-t=a$.
Deleting these endpoints gives $[B_j,A_{j+1}]$ for $j<b$,
the segments of $\U_{a+1,b-1}$. Both Speh representations are
self-dual. Thus the earlier calculation of the smooth dual of
smooth $\Ext$ already gives the lower bound at these jumps.
Theorem~\ref{jump} identifies the functor on \emph{all} smooth
modules, for either sign of $t$. Theorem~\ref{types}
also specifies the compact types at every intermediate degree.

For the corresponding projective dimension problem over $\mathbb R$
and $\mathbb C$, Fan \cite[Theorem 4.1 and Corollary 4.5]{Fan}
computes the projective dimension of the polynomial Gaussian module
in the category of $(\mathfrak g,K)$-modules. Its projectivity
threshold is again $m\ge2n-1$.

\subsection{Proof strategy}
We prove the upper bounds first. The jump case then supplies
the representations that attain them.

\smallskip
\noindent\textit{Why a rectangle?}
Take $[\lambda]\subseteq\T_i^{n,m}(M)^{I_m}$ with $iw>0$.
The two filtrations in Sections~\ref{rank} and \ref{columns} give
\[
 \begin{aligned}
 \text{rank filtration}&\quad\Longrightarrow\quad\lambda_1\ge w,\\
 \text{column filtration},\ B_i\not\subseteq\lambda
   &\quad\Longrightarrow\quad (X_1,X_m)=(Q^{-c},Q^c),\quad 2c=1-t .
 \end{aligned}
\]
The two end coordinates force a single removable corner
(Lemma~\ref{corner}). Hence $\lambda=(u^p)$ with
\[
 u=\lambda_1\ge w,\qquad p=u+1-t\ge i+1,
\]
contradicting $B_i\not\subseteq\lambda$. Section~\ref{bound}
passes from this constraint to arbitrary compact types.

\smallskip
\noindent\textit{Why one copy?}
At a jump, the two rectangles meet in $((b-1)^a)$. Only the rank
$a(b-1)$ stratum contributes to the target shape. Its multiplicity
in degree $a$ is $\dim H_a(G_a,\St_a)=1$.
Write $S=\U_{a,b}$ and $\lambda=((b-1)^{a+1})$.
The target has only the shape $\lambda$. One scalar on the
first Jacquet block then gives the first isomorphism below,
\[
 \T_a^{n,m}(M)\simeq\U_{a+1,b-1}\otimes[\T_a^{n,m}(M)]_\lambda,
 \qquad [\T_a^{n,m}(M)]_\lambda\simeq\Hom_{G_n}(B,M).
\]
Section~\ref{one} uses both end characters on the source to identify
$B$. Its multiplicity is $\dim\Hom_{G_n}(B,S)=1$.

\smallskip
\noindent\textit{Why all degrees?}
For $r\le m$ put $q=m-r$. Section~\ref{realise} starts with the
pair $(n-q,r)$ of Lemma~\ref{initial}. Adding cuspidal factors of
total rank $q$ preserves $t$ and gives a simple input for each
block allowed by \eqref{blocktest}.

\section{Normalisation, homology and rank}\label{rank}
\subsection{Two characters on the inner form}
For $G=G_{k+j}$ let $P_{k,j}$ be the upper block parabolic,
$L=G_k\times G_j$ its Levi subgroup and $U$ its unipotent radical.
Use normalised induction $i_{k,j}$ and $R_{k,j}V=\delta_{k,j}^{-1/2}V_U$.

\begin{lem}[Haar factors]\label{jacobian}
For $x\in M_{k,j}(D)$ and $(a,d)\in L$,
\begin{equation}\label{modulus}
 \frac{\dd(axd^{-1})}{\dd x}=\delta_{k,j}(a,d)=\nu(a)^j\nu(d)^{-k}.
\end{equation}
In particular, the factor in \eqref{osc} makes the action unitary on
$L^2(M_{n,m}(D))$.
\end{lem}
\begin{proof}
Scalar extension to a splitting field gives
\[
 M_{k,j}(D)\longmapsto M_{kf,jf},\qquad
 \det(x\mapsto axd^{-1})=\Nrd(a)^{jf}\Nrd(d)^{-kf}.
\]
Take absolute values and identify $U$ with this additive group.
In particular \cite[Notation and convention]{NS},
\[
 \alpha(\varpi_D)=q_F^{-1},\qquad
 \nu(\varpi_D)=[\oo:\pr]^{-1}=q_F^{-f}.\qedhere
\]
\end{proof}

For comparison with the character $|\Nrd|_F$ in
\cite[(1.4), pp.~721--722]{Min}, let $\omega^\flat$ denote
\eqref{osc} with $\alpha$ in place of $\nu$. Put
\[
 \xi=\alpha^{m(f-1)/2}\quad\text{on }G_n,\qquad
 \eta=\alpha^{-n(f-1)/2}\quad\text{on }H_m.
\]
Since $\alpha/\nu=\alpha^{1-f}$,
\begin{equation}\label{twists}
 \omega^\flat=(\xi\bo\eta)\otimes\omega,\qquad
 \T_i^\flat(M)\simeq\eta\otimes\T_i^{n,m}(\xi\otimes M).
\end{equation}
For compact $K\subseteq H_m$, $(\omega^\flat)^K=\xi\otimes\omega^K$.
Twisting preserves projective dimension and permutes simple inputs.
As $\eta|_{C_m}=1$, all supports in Theorem~\ref{types} are unchanged.
At a jump, moving $\xi$ across $\Hom$ in \eqref{mainhom} gives
\begin{equation}\label{flatlift}
 \T_a^\flat(M)\simeq
 \Hom_{G_n}(\xi^{-1}\otimes\U_{a,b},M)
       \otimes(\eta\otimes\U_{a+1,b-1}).
\end{equation}
For example, $f=n=m=2$ gives $(a,b)=(1,2)$ and
\[
 \begin{array}{c|cc}
 M & \T_1^{2,2}(M) & \T_1^\flat(M)\\\hline
 \one_2 &\St_2&0\\
 \alpha^{-1}&0&\alpha^{-1}\otimes\St_2 .
 \end{array}
\]

\subsection{Duality and induction}
Write $\Tor_i^G(A,M)=H_i(G,A\otimes M)$, with tensor products over
$\C$. Actions of commuting groups are understood.
For a compact open subgroup $J\subseteq G$ put $P_J=\cind_J^G\one$.
We use the identities
\[
 (P_J\otimes M)_G=M_J\simeq M^J=\Hom_G(P_J,M).
\]
Here $M_J$ denotes coinvariants and the isomorphism is averaging.
In particular, sums of the $P_J$ give projective resolutions in
either variable for $\Tor$ \cite[Lemmas 2.1 and 3.1]{APS}.

For arbitrary smooth modules, Nori and Prasad
\cite[Lemma 3.1(a)]{NP} give
\begin{equation}\label{dualTor}
 \Tor_i^G(A,M)^*\simeq\Ext^i_G(A,M^\vee).
\end{equation}
Both sides vanish when $A$ and $M^\vee$ have disjoint Bernstein
supports \cite{Ber}, \cite[Theorem 7.14]{FP}.
For admissible $X$, put $M=X^\vee$ in \eqref{dualTor}.
Taking smooth vectors and using $X^{\vee\vee}=X$ gives
\[
 \Ext^i_{G_n}(\omega,X)_{\sm}\simeq\T_i^{n,m}(X^\vee)^\vee .
\]

\keep
\begin{lem}[Induction and contraction]\label{balance}
For $G=G_{k+j}$, $L=G_k\times G_j$ and an auxiliary group $H$,
\begin{align}
 \Tor_i^G(i_{k,j}A,M)&\simeq\Tor_i^L(A,R_{k,j}M),\label{shapiro}\\
 \Tor_i^{G_k\times H}(\R_k\bo W,V)&\simeq\Tor_i^H(W,V).
 \label{regular}
\end{align}
In \eqref{regular}, $V$ is a $G_k\times H$-module, $W$ an $H$-module.
The two copies of $G_k$ act on $\R_k$ by $f(x)\mapsto f(a^{-1}xb)$.
Contracting either leaves the action of $G_k$ on $V$.
\end{lem}
\begin{proof}
\emph{Induction.} Put $P=P_{k,j}$. Apply the tensor identity
and integration of densities \cite[proof of Corollary 2.4.3]{Cas},
\[
 (i_{k,j}A\otimes M)_G
 \simeq(\delta_P^{-1/2}A\otimes M|_P)_P
 \simeq(A\otimes R_{k,j}M)_L .
\]
Resolve $M$ and use the exact adjunction $R_{k,j}\dashv i_{k,j}$
\cite[Lemma 3.2]{APS}.

\emph{Contraction.} On $\R_k\otimes V=C_c^\infty(G_k,V)$ put
$\beta F(x)=V(x^{-1})F(x)$. Then
\[
 \begin{aligned}
 ((a,b)F)(x)&=V(a)F(a^{-1}xb),\\
 \beta((a,b)F)(x)&=V(b)(\beta F)(a^{-1}xb).
 \end{aligned}
\]
The inverse multiplies by $V(x)$. Integration identifies
$(\R_k)_{G_k}$ with $\C$ and is right invariant. Thus
\[
 (\R_k\otimes V)_{G_k}\simeq V,\qquad
 [F]\longmapsto\int_{G_k}(\beta F)(x)\dd x .
\]
For a projective resolution $P_\bullet\to W$ use
$\R_k\bo P_\bullet$, projective by \cite[Lemma 2.4]{APS}
and the compact induction model. Inversion exchanges the translations.
\end{proof}

\subsection{The rank filtration}
For the orbit filtration see \cite[\S2]{Min}, \cite[\S5.1]{APS},
\cite{MT} and \cite[Lemma 3.3]{CL}. Set $X_{\ge k}=\{x\in M_{n,m}(D):\rk x\ge k\}$ and
$\tau_k=\Sc(X_{\ge k})/\Sc(X_{\ge k+1})$ with action \eqref{osc}.
Put $j=n-k$, $l=m-k$.

\keep
\begin{lem}[A single rank]\label{stratum}
For $0\le k\le\min(n,m)$ we have
\begin{equation}\label{layer}
 \Tor_i^{G_n}(\tau_k,M)
 \simeq \nu^{j/2}|_{H_l}\times
 H_i\big(G_j,\nu^{-l/2}\otimes R_{k,j}M\big).
\end{equation}
Here $G_k$ acts as $H_k$. Both sides vanish for $i>j$.
\end{lem}
\begin{proof}
Write $E(X)=\left(\begin{smallmatrix}X&0\\0&0\end{smallmatrix}\right)$
with $X\in G_k$. The parabolic conventions are fixed by
\[
 gE(1_k)=E(1_k)h\ \Longleftrightarrow\
 g_{21}=h_{12}=0,\quad g_{11}=h_{11}.
\]
Thus in \cite[(4.1)--(4.2), pp.~5--6]{Dro} the inducing group is
$P_{k,j}\times\overline P_{k,l}$. For Levi elements $(a,d)$ and
$(b,e)$ we have $g^{-1}E(X)h=E(a^{-1}Xb)$ and fibre action
\begin{equation}\label{fibre}
 \nu(d)^{-l/2}\nu(e)^{j/2}
 \left(\frac{\nu(b)}{\nu(a)}\right)^{(m+j)/2} f(a^{-1}Xb),
 \qquad m+j=n+l .
\end{equation}
Multiplication by $\nu(X)^{(m+j)/2}$ intertwines \eqref{fibre}
with the action without the ratio.
Apply \eqref{shapiro} and \eqref{regular}, then conjugate
$\overline P_{k,l}$ to $P_{l,k}$. The bound is
$\operatorname{cd}(G_j)\le j$ \cite[\S3.4]{FP}.
\end{proof}

\subsection{Top degree and simple coefficients}
For homological duality in the smooth category see Schneider and
Stuhler \cite{ScSt}, Nori and Prasad \cite{NP}, and
Fr\u{a}\c{t}il\u{a} and Prasad \cite{FP}. We need the last
differential of a finite projective resolution.
On $\R=\Sc(G)$ take the commuting left actions
$\ell(g)f(x)=f(g^{-1}x)$ and $r(g)f(x)=f(xg)$.
Put $L^\dagger=\Hom_{G,\ell}(L,\R)$, with $(g\phi)(v)=r(g)\phi(v)$.

For a finitely generated projective $L$, the same holds for $L^\dagger$.
Tensor--Hom duality and biduality
\cite[Lemma 2.16 and Proposition 2.24]{FP} give
\begin{equation}\label{dag}
 (L\otimes M)_G\simeq\Hom_G(L^\dagger,M),\qquad
 (L^\dagger\otimes X)_G\simeq\Hom_G(L,X).
\end{equation}
To fix the action convention, take $P_J=\R e_J$,
$e_J=\one_J/\operatorname{vol}(J)$. The identification is
\[
 P_J^\dagger\xrightarrow[\phi\mapsto\phi(e_J)]{\sim}e_J\R
       \xrightarrow[f(g)\mapsto f(g^{-1})]{\sim}\R e_J .
\]
Thus for $\phi\in L^\dagger$ the maps in \eqref{dag} are respectively
\[
 [v\otimes m]\mapsto
 \left(\phi\mapsto\int_G\phi(v)(g)\,g^{-1}m\dd g\right),\qquad
 [\phi\otimes x]\mapsto
 \left(v\mapsto\int_G\phi(v)(g)\,gx\dd g\right).
\]

\keep
\begin{lem}[Representability in top degree]\label{toprep}
Let $P$ be finitely generated with $\pd_G P\le a$, $a\ge0$.
Then $D_a(P)=\Ext^a_G(P,\R)$ is smooth and finitely generated.
Naturally in all variables,
\begin{equation}\label{top}
 \Tor_a^G(P,M)\simeq\Hom_G(D_a(P),M),\qquad
 \Ext^a_G(P,X)\simeq(D_a(P)\otimes X)_G .
\end{equation}
A map $u:P'\to P$ induces $D_a(u):D_a(P)\to D_a(P')$.
If $P\ne0$ and $a=\pd_G P$, then $D_a(P)$ has a simple quotient,
and every such quotient $M$ satisfies $\Tor_a^G(P,M)\ne0$.
\end{lem}
\begin{proof}
Take a resolution by finitely generated projectives
\cite[VI.7.5]{Ren}, \cite[\S3.4 and Theorem 7.15]{FP}. The $a$th syzygy is projective,
so we may stop there. With $P_{-1}=0$, put
\[
 d:P_a\to P_{a-1},\qquad
 D_a(P)=\coker(d^\dagger:P_{a-1}^\dagger\to P_a^\dagger).
\]
For $a=0$ take $P_0=P$ and $d=0$. Now \eqref{dag} gives finite
generation and the two identities
\[
 \begin{aligned}
 \ker\big((d\otimes1_M)_G\big)
   &\simeq\ker\Hom_G(d^\dagger,M)=\Hom_G(D_a(P),M),\\
 \coker\Hom_G(d,X)
   &\simeq\coker\big((d^\dagger\otimes1_X)_G\big)=(D_a(P)\otimes X)_G .
 \end{aligned}
\]
Comparison up to homotopy gives naturality.

If $a=\pd_G P$ and $P\ne0$, dimension shifting gives some $X$ with
\[
 0\ne\Ext^a_G(P,X)\simeq(D_a(P)\otimes X)_G
 \quad\Longrightarrow\quad D_a(P)\ne0 .
\]
Take a simple quotient by finite generation and apply \eqref{top}.
\end{proof}

\subsection{Detection at a compact level}
\begin{lem}[Detecting a compact type]\label{cyclic}
Let $C\subseteq G$ be compact open and $\tau\in\Irr C$.
If $V$ is generated by a copy of $\tau$, it has a simple quotient
and every nonzero quotient contains $\tau$. For arbitrary $V$,
\[
 \Hom_C(\tau,V)\ne0
 \ \Longleftrightarrow\
 \Hom_C(\tau,\pi)\ne0\quad\text{for some simple subquotient }\pi .
\]
\end{lem}
\begin{proof}
Put $W=\langle G\tau\rangle$. For every proper $W'\subsetneq W$,
\[
 W'\cap\tau=0,\qquad \tau\into W/W'.
\]
Take $W'$ maximal by finite generation. Conversely,
$\Hom_C(\tau,-)$ is exact.
\end{proof}
\keep
For $T$ a finite-dimensional smooth $C_m$-module write
$F_T(Y)=\Hom_{C_m}(T,Y)$ and $\omega_T=F_T(\omega)$.
Conjugate a compact open $K$ into $C_m$ using a $K$-stable lattice.
Frobenius reciprocity identifies the level functor with one such test,
\begin{equation}\label{permtest}
 T_K=\C[C_m/K],\qquad F_{T_K}(Y)\xrightarrow{\sim}Y^K,\quad
                         f\longmapsto f([K]).
\end{equation}

\begin{lem}[Finite generation]\label{fg}
Every $\omega_T$, in particular every $\omega^K$, is finitely generated
over $G_n$.
\end{lem}
\begin{proof}
Take $J=C_m(d)\subseteq\ker T$, where
$C_s(d)=\ker(C_s\to\GL_s(\oo/\pr^d))$ and $d\ge1$.
Put $P^c=\overline P_{k,l}\cap C_m$. At a representative
$x$ of $P^c\backslash C_m/J$, the compact model of \eqref{fibre} gives
\[
 F\longmapsto F(x)\in V^{P^c\cap xJx^{-1}}=V^{P^c\cap J},
 \qquad F_v(pxu)=p v
\]
with $V$ the inducing space and $F_v$ zero off $P^cxJ$.
Since $\operatorname{pr}_1(P^c\cap J)=C_k(d)$,
\[
 \tau_k^J\simeq
 \bigoplus_{P^c\backslash C_m/J}
 i_{k,j}\big((\cind_{C_k(d)}^{G_k}\one)\bo\nu^{-l/2}\big).
\]
The compact induction is cyclic. Parabolic induction preserves
finite generation \cite[VI.7.5]{Ren}, \cite[Theorem 7.16]{FP}.
Exact $J$-invariants in the rank filtration now give finite generation
of $\omega^J$. Conclude by averaging,
\[
 \omega_T=(T^*\otimes\omega^J)^{C_m/J}\mid T^*\otimes\omega^J ,
\]
where $\mid$ denotes a $G_n$-direct summand.
\end{proof}

\keep
\begin{lem}[Compact levels]\label{detect}
If $\omega_T\ne0$, then
\begin{equation}\label{detectT}
 \pd_{G_n}\omega_T=\max\{i:\exists M\in\Irr G_n,\
                              F_T(\T_i^{n,m}(M))\ne0\}.
\end{equation}
For $K\subseteq H_m$ compact open,
\begin{align}
 \pd_{G_n}\omega^K
  &=\max\{i:\exists M\in\Irr G_n,\ \T_i^{n,m}(M)^K\ne0\},\label{detectK}\\
 \pd_{G_n}\omega&=\sup_K\pd_{G_n}\omega^K.\label{sup}
\end{align}
Both maxima are unchanged if $M$ ranges over all smooth modules.

For $F=F_T$ or $(-)^K$, set $W=F(\omega)$.
If $\T_j^{n,m}=0$ for $j>a\ge0$, then naturally in $M$,
\begin{equation}\label{compactrep}
 \Hom_{G_n}(D_a(W),M)\simeq\Tor_a^{G_n}(W,M)
                      \simeq F(\T_a^{n,m}(M)).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{permtest} it suffices to take $F=F_T$.
Compact averaging is exact and commutes with $G_n$-coinvariants.
Resolving $M$ gives
\begin{equation}\label{levelTor}
 F(\T_i^{n,m}(M))\simeq\Tor_i^{G_n}(W,M).
\end{equation}
If $W\ne0$, Lemma~\ref{fg} and \cite[\S3.4]{FP} give finite
generation and $d=\pd_{G_n}W\le n$. By Lemma~\ref{toprep},
\[
 \Tor_{>d}^{G_n}(W,-)=0,\qquad
 \Tor_d^{G_n}(W,M)\ne0\quad\text{for some }M\in\Irr G_n .
\]
For $T=T_K$, the vector $\one_{M_{n,m}(\oo)}$ gives $\omega^K\ne0$.
For \eqref{sup} use
\[
 \omega=\bigoplus_{\tau\in\Irr C_m}\omega_\tau\otimes\tau,\qquad
 \omega_\tau\otimes\tau\mid\omega^{C_m(d)}\mid\omega
          \quad(C_m(d)\subseteq\ker\tau).
\]
Vanishing above $a$ gives $\pd_{G_n}W\le a$ for $W\ne0$.
Now \eqref{top} and \eqref{levelTor} give \eqref{compactrep},
also for $W=0$.
\end{proof}

\begin{lem}[Central action on homology]\label{central}
Let $A,M$ be smooth $G$-modules and $z\in Z(G)$. Then
\[
 H_i(G,A(z))=\Id,\qquad
 \Tor_i^G(A(z),1_M)=\Tor_i^G(1_A,M(z^{-1})).
\]
\end{lem}
\begin{proof}
On a projective resolution of $A$, the action of $z$ lifts $A(z)$
and becomes the identity on coinvariants. Apply this also to
$A\otimes M$, using
\[
 A(z)\otimes1_M=(A\otimes M)(z)\,(1_A\otimes M(z^{-1})).\qedhere
\]
\end{proof}

\section{Jacquet modules at the two ends}\label{columns}
Write $Y=\T_i^{n,m}(M)$ and
\[
 c=(1-t)/2,\qquad b_0=(1+t)/2,\qquad t=m-n.
\]
Write $\ur$ for the unramified block of $G_1=D^\times$.
A cuspidal block on $G_s$ has inertial class $[G_s,\sigma]$ with
$\sigma$ cuspidal. Superscripts $G,H$ distinguish the two groups.

We shall use the same column filtration twice. On the output it
computes a Jacquet module of $Y$. On the input it tests $Y$ on
parabolically induced modules.

\subsection{The geometric input}
\begin{lem}[Exchange and reversal]\label{fourier}
Fourier transformation exchanges the two groups in $\omega_{n,m}$.
For $w_s$ the reversing permutation, the maps
\[
 \iota_s\colon \GL_s(D)\longrightarrow\GL_s(D^\op),\qquad
 g\longmapsto w_s\,{}^tg^{-1}w_s^{-1}
\]
transport $\omega_{n,m}^D$ to $\omega_{n,m}^{D^\op}$. They interchange
the two ends of an upper flag and invert $\nu$.
\end{lem}
\begin{proof}
For the pairing $\psi(\Trd(xy))$, with $\psi$ nontrivial, change
variables in the Fourier integral using \eqref{modulus}. This gives
\[
 \widehat{\omega_{n,m}(g,h)\Phi}(y)
 =\nu(h)^{-n/2}\nu(g)^{m/2}\widehat\Phi(h^{-1}yg).
\]
Put $y^\sharp=w_n\,{}^ty\,w_m^{-1}$ over $D^\op$. Then
\[
 (h^{-1}yg)^\sharp=\iota_n(g)^{-1}y^\sharp\iota_m(h),\qquad
 \delta_{s-j,j}\circ\iota_s=\delta_{j,s-j} .
 \qedhere
\]
\end{proof}

\keep
\begin{lem}[Partial Fourier transform]\label{partial}
Let $1\le s\le m$, $l=m-s$. Write $x=(X,W)$ with $X\in M_{n,s}(D)$.
In the Fourier variable $\zeta\in M_{l,n}(D)$ dual to $W$, put
\[
 \mathcal Z=\{(X,\zeta):\zeta X=0\},\qquad
 \chi_s(g,b,e)=\nu(g)^{(m-2s)/2}\nu(b)^{(n-l)/2}\nu(e)^{(s-n)/2}.
\]
Then $R^H_{s,l}\omega\simeq\Sc(\mathcal Z)$, with action
\begin{equation}\label{partialaction}
 \Psi(X,\zeta)\longmapsto \chi_s(g,b,e)\Psi(g^{-1}Xb,e^{-1}\zeta g).
\end{equation}
\end{lem}
\begin{proof}
With Fourier kernel $\psi(\Trd(\zeta W))$,
\[
 W\longmapsto W+XZ
 \quad\Longrightarrow\quad
 \Psi\longmapsto\psi(-\Trd(\zeta XZ))\Psi .
\]
Nondegeneracy of the reduced trace pairing gives
\[
 \bigcap_Z\{(X,\zeta):\psi(-\Trd(\zeta XZ))=1\}=\mathcal Z .
\]
By \cite[Lemma 3.1]{Min}, the span of the action differences is the
kernel of restriction. Extension from the closed set $\mathcal Z$
gives surjectivity. By \eqref{modulus},
\[
 \chi_s=
 \underbrace{\nu(g)^{-m/2}\nu(b)^{n/2}\nu(e)^{n/2}}_{\text{matrix action}}
 \underbrace{\nu(g)^l\nu(e)^{-n}}_{\text{Fourier Jacobian}}
 \underbrace{\nu(b)^{-l/2}\nu(e)^{s/2}}_{\text{Jacquet factor}} .\qedhere
\]
\end{proof}

\keep
\begin{lem}[Column filtration]\label{columnsgeom}
Filter $\Sc(\mathcal Z)$ by the open sets $\rk X\ge p$. Put
$\J_p=\Sc(\mathcal Z\cap\{\rk X=p\})$ and $l=m-s$. Then
\begin{equation}\label{colpieces}
 \begin{aligned}
 \J_0&\simeq (\nu^{-s/2}\bo\nu^{(n-l)/2}\bo\nu^{s/2})
            \otimes\omega_{n,l},\\
 \J_p|_{H_s}&\text{ is properly parabolically induced}
                                      &&(0<p<s,\ p\le n),\\
 \J_s&\simeq i^G_{s,n-s}(\R_s\bo\omega_{n-s,l})
                                      &&(s\le n).
 \end{aligned}
\end{equation}
Set $\J_p=0$ if $p>n$. On $\R_s$ use $(a,b)f(X_0)=f(a^{-1}X_0b)$ as in
Lemma~\ref{balance}. In the first line the order is $G_n,H_s,H_l$,
with $H_s$ acting trivially on $\omega_{n,l}$.
\end{lem}
\begin{proof}
Apply \cite[Proposition 3.2]{Min} with \eqref{partialaction}.
For $D=F$ compare \cite[Proposition 3.4]{CL}.
At $p=0$ invert the Fourier transform.
For $p>0$ the two projections are
\[
 \begin{array}{c|c|c}
   &\text{map}&\text{stabiliser of the standard subspace}\\\hline
  p<s & X\mapsto\ker X & P_{s-p,p}\subseteq H_s\\
  p=s & X\mapsto\im X & P_{s,n-s}\subseteq G_n .
 \end{array}
\]
In both cases the unipotent radical fixes the fibre pointwise.
At $p=s$ use
\[
 X=\binom{X_0}{0},\quad \zeta=(0,\zeta_0),\quad
 X_0\in G_s,\quad g=\diag(a,d).
\]
The normalised fibre factor is
\[
 \delta_{s,n-s}(a,d)^{-1/2}\chi_s(g,b,e)
  =\left(\frac{\nu(b)}{\nu(a)}\right)^{(n-l)/2}
     \nu(d)^{l/2}\nu(e)^{-(n-s)/2}.
\]
Multiply by $\nu(X_0)^{(n-l)/2}$. The remaining action on $\zeta_0$
is $\omega_{l,n-s}(e,d)$. Apply Lemma~\ref{fourier}.
\end{proof}

\subsection{The open and closed terms}
On a Levi, let $\T_i$ act on the second factor. Set a term equal to
zero if a group size is negative. Write
\begin{align*}
 \mathcal D_s(M)&=\T_i^{n-s,m-s}(R^G_{s,n-s}M)
                                 &&(1\le s\le m),\\
 \mathcal A_s(N)&=\T_i^{n,m}(i^G_{s,n-s}N)
                                 &&(1\le s\le n),\\
 \mathcal B_s(N)&=i^H_{s,m-s}\big(\T_i^{n-s,m-s}(N)\big)
                                 &&(1\le s\le n).
\end{align*}
Here $N$ is a $G_s\times G_{n-s}$-module and $G_s$ is identified
with $H_s$ in the smaller lift.

\Needspace{17\baselineskip}
\begin{lem}[The two column maps]\label{match}
The open strata give natural maps
\begin{equation}\label{peel}
 \mathcal D_s(M)\longrightarrow R^H_{s,m-s}Y,\qquad
 \mathcal B_s(N)\longrightarrow\mathcal A_s(N).
\end{equation}
For a cuspidal first block $e\ne\ur$, the first map is an
isomorphism after applying $e$, and the second if $eN=N$.

For $s=1$ the sequences
\begin{equation}\label{ends}
 \begin{aligned}
 \mathcal D_1(M)&\longrightarrow R^H_{1,m-1}Y\longrightarrow L_i(M)
                                         &&(m\ge1),\\
 L'_{i+1}(N)\longrightarrow\mathcal B_1(N)&\longrightarrow
        \mathcal A_1(N)\longrightarrow L'_i(N) &&(n\ge1)
 \end{aligned}
\end{equation}
are exact at each interior term. Write $\J_0^H$ for the first term
of \eqref{colpieces} with $s=1$, and $\J_0^G$ for its exchanged
version. Then
\[
 \begin{aligned}
 L_i(M)&=\Tor_i^{G_n}(\J_0^H,M), & H_1&\text{ acts by }\nu^c,\\
 L'_i(N)&=\Tor_i^{G_1\times G_{n-1}}(\J_0^G,N),&
 \J_0^G&=\nu^{b_0}\bo V,\\
 V&=(\nu^{-1/2}\bo\nu^{1/2})\otimes\omega_{m,n-1}
    &&\text{on }H_m\times G_{n-1}.
 \end{aligned}
\]
\end{lem}
\begin{proof}
By exactness, exchange and \eqref{shapiro},
\[
 \begin{aligned}
 R^H_{s,m-s}Y&=\Tor_i^{G_n}(R^H_{s,m-s}\omega,M),\\
 \mathcal A_s(N)&=\Tor_i^{G_s\times G_{n-s}}(R^G_{s,n-s}\omega,N).
 \end{aligned}
\]
Contract the open terms by \eqref{regular}. For a cuspidal $e\ne\ur$,
\[
 e\J_p=0\quad(0\le p<s)
\]
on the first block. Indeed $0<p<s$ gives proper induction, while
$p=0$ gives a character, cuspidal only in rank one and then unramified.
On the input side use the same vanishing for $e^\vee$ and
\eqref{dualTor}. For $s=1$ the long exact sequences give
\eqref{ends} with the characters from \eqref{colpieces}.
\end{proof}

\keep
\begin{lem}[The unramified line]\label{line}
The projector $\ur$ on the first $G_1$ is averaging over
$\oo^\times$. For $N=\ur N$, the operator $z_N=N(\varpi_D,1)$
is a natural endomorphism, and
\[
               L'_i(z_N)=\nu^{-b_0}(\varpi_D)\Id .
\]
\end{lem}
\begin{proof}
Put $J=\oo^\times\triangleleft G_1$. Since $G_1/J\simeq\Z$,
the central projector $e_J$ selects precisely $\ur$
\cite[Theorem 7.14]{FP}. For $N=\ur N$, both $\nu^{b_0}$ and
the first factor of $N$ are trivial on $J$.

Exact $J$-coinvariants preserve projectives by adjunction to inflation.
Thus for $A=\J_0^G\otimes N$,
\[
 L'_i(N)=H_i(\Z\times G_{n-1},A).
\]
For $\bar\varpi_D\in G_1/J$, Lemma~\ref{central} gives
\[
 \Id=H_i(\Z\times G_{n-1},A(\bar\varpi_D,1))
    =\nu^{b_0}(\varpi_D)L'_i(z_N).\qedhere
\]
\end{proof}

\Needspace{15\baselineskip}
\begin{cor}[Induced inputs]\label{input}
Suppose, on every smooth input, that
\begin{equation}\label{prior}
 \T_i^{n-s,m-s}=0\qquad(1\le s\le\min(n,m)).
\end{equation}
Then $\mathcal A_s$ vanishes on each cuspidal first block except $\ur$.
On $\ur$ one has
\begin{equation}\label{src}
 \mathcal A_1\big(N(\varpi_D,1)\big)=\nu^{-b_0}(\varpi_D)\Id .
\end{equation}
For induction from $(n-s,s)$ the same vanishing holds on cuspidal
last blocks other than $\ur$. On $\ur$ the last scalar is
$\nu^{b_0}(\varpi_D)$.
\end{cor}
\begin{proof}
By \eqref{prior}, $\mathcal B_s=0$. Equations~\eqref{peel}
and \eqref{ends} give
\[
 e\ne\ur:\ \mathcal A_s|_e=0,\qquad
 e=\ur:\ \mathcal A_1|_e\hookrightarrow L'_i|_e .
\]
Writing $j_N$ for this natural injection, Lemma~\ref{line} gives
\[
 j_N\mathcal A_1(z_N)=L'_i(z_N)j_N
        =\nu^{-b_0}(\varpi_D)j_N .
\]
Cancel $j_N$ to obtain \eqref{src}.
Lemma~\ref{fourier} sends the last uniformiser to the inverse
uniformiser of $D^\op$.
\end{proof}

For the corresponding segment formulas for smooth $\Ext$ when
$n\le m$, see \cite[Corollary 3.5]{CL} and \cite[(4.5)]{Dro}.
The following identity holds for either sign of $m-n$.
The inverse in Lemma~\ref{central} fixes the exceptional exponent.

\keep
\begin{cor}[Adding a cuspidal factor]\label{pass}
Let $1\le s\le\min(n,m)$ and $\sigma\in\Irr G_s$ be cuspidal.
Exclude $\sigma=\nu^{-b_0}$ for $s=1$. For all $i\ge0$,
without \eqref{prior},
\begin{equation}\label{transport}
 \T_i^{n,m}(\sigma\times M)
   \simeq \sigma\times\T_i^{n-s,m-s}(M).
\end{equation}
\end{cor}
\begin{proof}
Put $N=\sigma\bo M$. Outside $\ur$ use \eqref{peel}.
For $\sigma\in\ur$, naturality and Lemma~\ref{line} give
\[
 \underbrace{\big(\sigma(\varpi_D)-\nu^{-b_0}(\varpi_D)\big)}_{\ne0}
      L'_j(N)=0\qquad(j\ge0).
\]
Thus $L'_{i+1}(N)=L'_i(N)=0$. Apply \eqref{ends}.
\end{proof}

\section{The Iwahori coordinates and compact types}\label{hecke}
Let $I=I_s$, $\Hh_s=\Hh(G_s,I)$, $\Ho_s=\Hh(C_s,I)$ and
$\operatorname{vol}(I)=1$. We use left modules, with
\[
 \one_{IgI}v=\sum_{xI\subseteq IgI}\pi(x)v,\qquad
 \mathfrak s_0=[(D^\times)^s,\one].
\]
The principal block is the block of $\mathfrak s_0$.
For $s=0$ both algebras are $\C$, with simple module $[\varnothing]$.

The equivalence \eqref{ig} and the Jacquet formula \eqref{jac} do
not require admissibility. By contrast, the compact multiplicity
formula in Proposition~\ref{char} uses finite length.
Two uniformisers occur below. A central element built from
$\varpi_F$ verifies the cover condition. A single step in the
valuation lattice uses $\varpi_D$.

\subsection{The principal block and Jacquet projection}
Let $P_0=TN$ be upper minimal, $T=(D^\times)^s$,
$T^0=(\oo^\times)^s$. For $P=LU$ standard, let $p_U$ denote the
projection to the normalised Jacquet module and put $I_L=I\cap L$.

\keep
\begin{lem}[The Iwahori cover]\label{cover}
The pair $(I,\one)$ covers $(T^0,\one)$. In particular
\begin{equation}\label{ig}
 \mathcal M(G_s)_{\mathfrak s_0}\simeq\Hh_s\text{-}\mathrm{Mod},
 \qquad V\longmapsto V^I .
\end{equation}
For any smooth $V$, $V^I=(e_{\mathfrak s_0}V)^I$ and
\begin{equation}\label{minproj}
             p_N:V^I\xrightarrow{\sim}(R_{P_0}V)^{T^0}.
\end{equation}
\end{lem}
\begin{proof}
For a parabolic with Levi $T$, order the indices as $i_1,\ldots,i_s$.
Elimination in this order gives the Iwahori decomposition.
Indeed at pivot $k$ the Schur complement satisfies
\[
 x'_{ij}=x_{ij}-x_{ik}x_{kk}^{-1}x_{kj}
       \equiv x_{ij}\pmod{\pr}\quad(i,j\ne k,\ i\ge j).
\]
Either $i>k$ or $k>j$. Thus each pivot remains a unit and
the triangular factors belong to $I$.

For $z=\diag(z_i)$ put $z_{i_a}=\varpi_F^{s-a}$. Then
\[
 z\in Z(T),\qquad z_{i_a}x z_{i_b}^{-1}=\varpi_F^{b-a}x
                   \quad(a<b).
\]
Thus $z$ is strongly positive and $\one_{IzI}$ is invertible by
\cite[Proposition 4.1.1]{Ros}. This verifies the cover conditions
of \cite[\S8]{BK}. Since $T/T^0\simeq\Z^s$, $(T^0,\one)$ is the
unramified type. Apply \cite[Theorems 8.3 and 7.9(iii)]{BK} and
\cite[Proposition 2.8]{FP}. For the projection on arbitrary smooth
modules see also \cite[Lemma A.2]{BS}.
Normalisation is trivial on $T^0$.
\end{proof}
For the Iwahori equivalence see \cite{Bor}. For semisimple types
on inner forms see \cite[Theorem B]{SS}.

\subsection{Translations and the Bernstein relation}
For $\mathbf a\in\Z^s$, write $t(\mathbf a)=\diag(\varpi_D^{a_i})$.
Put $t_r=\diag(\varpi_D\,1_r,1_{s-r})$ for $0\le r\le s$ and
\[
 A_r=Q^{-r(s-r)/2}\one_{It_rI},\qquad
 X_r=A_rA_{r-1}^{-1}\quad(r>0),\qquad T_j=\one_{Is_jI},
\]
where $s_j=(j,j+1)$.

\keep
\begin{lem}[Translation indices and Jacquet action]\label{indices}
For $g=w\,t(\mathbf a)$ with $w\in S_s$ one has
\begin{equation}\label{indexproducts}
 [I:I\cap gIg^{-1}]=Q^{\ell(g)},\qquad
 \ell(g)=\sum_{i<j}\left|a_i-a_j-\one_{\{w(i)>w(j)\}}\right|.
\end{equation}
On $V^I$, for $r>0$,
\begin{equation}\label{projectX}
 p_N A_r=(R_{P_0}\pi)(t_r)p_N,\qquad
 p_N X_r=(R_{P_0}\pi)(t_rt_{r-1}^{-1})p_N .
\end{equation}
\end{lem}
\begin{proof}
Write $\epsilon_{ij}=\one_{\{i>j\}}$. In position $(w(i),w(j))$
the entry ideals of $I$ and $gIg^{-1}$ for $i\ne j$ are
\[
 \pr^{\epsilon_{w(i),w(j)}}\quad\text{and}\quad
 \pr^{a_i-a_j+\epsilon_{ij}} .
\]
The diagonal entries remain units. Taking volumes in the matrix
space, opposite positions contribute the absolute difference of
the two exponents to $\ell(g)$.

For $u(X)=\left(\begin{smallmatrix}1&X\\0&1\end{smallmatrix}\right)$,
the upper right block gives the disjoint union
\[
 It_rI=\coprod_{X\in M_{r,s-r}(\oo/\pr)}u(\widetilde X)t_r I,\qquad
 Q^{r(s-r)}=\delta_{P_0}(t_r)^{-1}.
\]
Here $\widetilde X$ is any lift. Thus
$p_N A_r=Q^{r(s-r)/2}p_N\pi(t_r)$. Take successive ratios.
\end{proof}

\keep
\begin{lem}[Bernstein coordinates]\label{bernstein}
The $X_k$ commute and $\{T_w X^{\mathbf a}:w\in S_s,\ \mathbf a\in\Z^s\}$
is a basis of $\Hh_s$, with $T_w=\one_{IwI}$ and
$X^{\mathbf a}=\prod_kX_k^{a_k}$. Moreover,
\begin{equation}\label{coords}
 (T_j-Q)(T_j+1)=0,\quad T_jX_{j+1}T_j=QX_j,\quad
 [T_j,X_k]=0\quad(k\ne j,j+1).
\end{equation}
\end{lem}
\begin{proof}
Use the valuation coordinates on $T/T^0=\Z^s$.
By \eqref{indexproducts} the chamber with
$\ell(wt)=\ell(w)+\ell(t)$ for all $w$ is $a_1\le\cdots\le a_s$.
Thus in \cite[Lemma 5.2.1(4) and \S5.3]{Ros} each $t_r^{-1}$
is dominant. For the linear anti-involution $h^\ast(g)=h(g^{-1})$,
\[
 A_r^\ast=\Theta_{-e_1-\cdots-e_r},\qquad
 X_r^\ast=\Theta_{-e_r},\qquad T_j^\ast=T_j .
\]
Here $e_r$ is the $r$th coordinate vector. Apply
\cite[Propositions 4.1.1, 5.4.1--5.4.2 and 5.5.1]{Ros}.
In particular the relation at $-e_j$ becomes
\[
 X_jT_j-T_jX_{j+1}=(Q-1)X_j
 \quad\Longrightarrow\quad T_jX_{j+1}=QX_jT_j^{-1} .\qedhere
\]
\end{proof}
For the split and abstract presentations see \cite{IM,Lus}.

\subsection{Coordinates on a Levi}
For block sizes $\mathbf d=(d_1,\ldots,d_e)$ with sum $s$, put
$c_j=\sum_{v<j}d_v$. Lemma~\ref{bernstein} gives the embedding
\[
 \jmath_{\mathbf d}:\bigotimes_j\Hh_{d_j}\hookrightarrow\Hh_s,\qquad
 X^{(j)}_k\mapsto X_{c_j+k},\quad T^{(j)}_k\mapsto T_{c_j+k}.
\]
Write $\jmath_{\mathbf d}^*$ for restriction of scalars.

\keep
\begin{lem}[Jacquet coordinates]\label{fixed}
For every smooth $V$ there is a natural isomorphism of
$\bigotimes_j\Hh_{d_j}$-modules
\begin{equation}\label{jac}
 p_U:\jmath_{\mathbf d}^*(V^I)\xrightarrow{\sim}
                  (R_{\mathbf d}V)^{\prod_j I_{d_j}}.
\end{equation}
\end{lem}
\begin{proof}
Put $N_L=N\cap L$. By \eqref{minproj} in $G_s$ and in each
Levi factor, both $p_N$ and $p_{N_L}$ below are invertible,
\[
 V^I\xrightarrow{\ p_U\ }(R_PV)^{I_L}
       \xrightarrow{\ p_{N_L}\ }(R_{P_0}V)^{T^0},\qquad p_N=p_{N_L}p_U.
\]
Here $\delta_{P_0}|_T=\delta_P|_T\,\delta_{P_0\cap L}|_T$.
For $r=c_j+k$, \eqref{projectX} gives
\[
 p_{N_L}X^{(j)}_kp_U
   =(R_{P_0}\pi)(t_rt_{r-1}^{-1})p_N=p_{N_L}p_U X_r .
\]
For $k<d_j$, use the common representatives in
\[
 I_Ls_rI_L/I_L\hookrightarrow Is_rI/I,\qquad
 \#(I_Ls_rI_L/I_L)=Q=\#(Is_rI/I).
\]
Since $\delta_P|_{C_s\cap L}=1$, $p_UT_r=T^{(j)}_kp_U$.
\end{proof}
For the split case compare \cite[Proposition 4.1]{CS}.

\subsection{Finite induction and branching}
For a partition or skew diagram $\theta$ with $s$ boxes, let
$\mathsf S_\theta(x)$ be Ram's tableau module with contents shifted
by $x\in\mathbb R$. Our conversion to \cite[Theorem 4.1]{Ram} is
\[
 q_{\rm Ram}=Q^{1/2},\qquad T_j^{\rm Ram}=Q^{-1/2}T_j,\qquad
 x_j^{\rm Ram}=X_j^{-1}.
\]
In particular,
\begin{equation}\label{content}
 X_jv_T=Q^{-x-\cc_T(j)}v_T,\qquad
 \cc_T(j)=\operatorname{col}_T(j)-\operatorname{row}_T(j).
\end{equation}
For a straight shape $\lambda$ set $E_\lambda(x)^I=\mathsf S_\lambda(x)$
via Lemma~\ref{cover}. Its finite restriction is $[\lambda]$
by \cite[Theorem 6.1]{Ram}. Put $E_\varnothing(x)=\one_0$.

\Needspace{15\baselineskip}
For $p+q=s$, let $\mathsf G,\mathsf B,\mathsf P,\mathsf L$ be the
reductions of $C_s,I_s,P_{p,q}\cap C_s,C_p\times C_q$.
Use the left action on functions satisfying $f(gp')=(p')^{-1}f(g)$.

\keep
\begin{lem}[Finite induction]\label{finite}
For smooth modules $A,B$ on $G_p,G_q$,
\begin{equation}\label{pier}
 (A\times B)^{I_s}\big|_{\Ho_s}
    \simeq\Ho_s\otimes_{\Ho_p\otimes\Ho_q}(A^{I_p}\bo B^{I_q}).
\end{equation}
\end{lem}
\begin{proof}
The compact model gives
\[
 (A\times B)^{C_s(1)}
  =\ind_{\mathsf P}^{\mathsf G}W,\qquad
 W=A^{C_p(1)}\bo B^{C_q(1)} .
\]
For $w\in W_0=W^{\mathsf B\cap\mathsf L}$ let $f_w$ be supported
on $\mathsf P$ with $f_w(1)=w$. The map $h\otimes w\mapsto hf_w$
is balanced since $T_jf_w=f_{T_jw}$ for $j\ne p$.
For each minimal $d\in S_s/(S_p\times S_q)$,
\[
 \begin{aligned}
 \mathsf B\cap\mathsf L&\subseteq d^{-1}\mathsf B d\cap\mathsf P
                         \subseteq\mathsf B,\\
 \operatorname{supp}(T_d f_w)&\subseteq\mathsf B d\mathsf P,\qquad
 (T_df_w)(d)=w .
 \end{aligned}
\]
Only $d\mathsf B$ contributes at $d$. The unipotent radical acts trivially
on $W$, so the map on each Bruhat cell is
\[
 T_d\otimes W_0\xrightarrow{\ \sim\ }
 \{f\in(\ind_{\mathsf P}^{\mathsf G}W)^{\mathsf B}:
     \operatorname{supp}f\subseteq\mathsf B d\mathsf P\}
 \xrightarrow{\ f\mapsto f(d)\ } W_0 .\qedhere
\]
\end{proof}

\Needspace{17\baselineskip}
\begin{lem}[A cut in a tableau]\label{cuttable}
For $\lambda\vdash s$, $p+q=s$,
\begin{equation}\label{restrict}
 \mathsf S_\lambda(x)|_{\Hh_p\otimes\Hh_q}
  \simeq\bigoplus_{\substack{\beta\subseteq\lambda\\|\beta|=p}}
        \mathsf S_\beta(x)\bo\mathsf S_{\lambda/\beta}(x).
\end{equation}
Write $s_\alpha$ for a Schur function and $c^\lambda_{\alpha,\gamma}$
for a Littlewood--Richardson coefficient. For $\alpha\vdash p$,
$\gamma\vdash q$,
\begin{equation}\label{lr}
 \dim\Hom_{\Ho_p\otimes\Ho_q}([\alpha]\bo[\gamma],[\lambda])
      =c^\lambda_{\alpha,\gamma}=c^\lambda_{\gamma,\alpha}.
\end{equation}
In particular $c^\lambda_{\beta,(q)}$ is $1$ if
$\beta\subseteq\lambda$ and $\lambda/\beta$ is horizontal, and $0$ otherwise.
\end{lem}
\begin{proof}
In \cite[Theorem 4.1]{Ram} the block generators preserve the shape
$\beta$ of the first $p$ boxes. On that summand the intertwiner is
\[
 v_T\longmapsto v_{T|_\beta}\otimes v_{(T|_{\lambda/\beta})-p}.
\]
By \cite[Theorem 6.1]{Ram}, the multiplicity in \eqref{lr} is
\[
 [s_\gamma]s_{\lambda/\alpha}=[s_\lambda](s_\alpha s_\gamma),
\]
with $s_{\lambda/\alpha}=0$ for $\alpha\not\subseteq\lambda$.
Use commutativity and Pieri's rule \cite[Ch.~I, (5.16)]{Mac}.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Rectangles from the two end coordinates}

\begin{lem}[Two scalar coordinates]\label{corner}
Let $W\simeq[\lambda]$ be an $\Ho_s$-submodule of an $\Hh_s$-module,
$s>0$. If $X_1|_W=Q^{-x}$, then $W$ is affine-stable and
$W\simeq\mathsf S_\lambda(x)$. If also $X_s|_W=Q^x$, then
$\lambda=(u^p)$ with $p-u=2x$.
\end{lem}
\begin{proof}
Since $T_j^{-1}\in\Ho_s$, the recursions
\[
 X_{j+1}=QT_j^{-1}X_jT_j^{-1},\qquad
 X_{j+1}^{-1}=Q^{-1}T_jX_j^{-1}T_j
\]
preserve $W$ and determine its affine action. By \eqref{content}
the tableau module has this action. Each removable corner can contain
$s$, so the second scalar condition gives
\[
 \{\lambda_j-j:\lambda_j>\lambda_{j+1}\}
   =\{\cc_T(s):T\text{ standard}\}=\{-2x\}.
\]
The contents strictly decrease with the row index. The unique corner
therefore has content $u-p=-2x$.
\end{proof}

\keep
\begin{lem}[A column in position $j$]\label{sign}
For $p,j\ge1$ put $D_{p,j}=(j^p)/((j-1)^p)$. Then
\begin{equation}\label{colid}
 \mathsf S_{D_{p,j}}(x)\simeq
     \big(\nu^{\,x+j-(p+1)/2}\St_p\big)^{I_p}.
\end{equation}
\end{lem}
\begin{proof}
By \cite[Lemma 8.1.2]{Cas}, $R_{P_0}\St_p=\delta_{P_0}^{1/2}$.
Equations~\eqref{minproj} and \eqref{projectX} give
$\dim\St_p^{I_p}=1$ and $X_r=Q^{-(p+1-2r)/2}$.
Thus $T_r^2=QX_r/X_{r+1}=1$, so \eqref{coords} gives $T_r=-1$.
The skew column is a translated sign module by \cite[Theorem 6.1]{Ram}.
Its exponents are
\[
 x+j-r=\left(x+j-\frac{p+1}{2}\right)+\frac{p+1-2r}{2}.
 \qedhere
\]
\end{proof}

\keep
\begin{lem}[Speh convention]\label{identify}
For $p,u\ge1$ put $E=E_{(u^p)}((p-u)/2)$. Then
\[
                      E\simeq\U_{p,u}\simeq\U_{p,u}^\vee .
\]
\end{lem}
\begin{proof}
Put $\sigma_j=\nu^{j-(u+1)/2}\St_p$.
Successive cuts in \eqref{restrict} select the column tableau
\[
 (u^p)\supset((u-1)^p)\supset\cdots\supset(1^p)\supset\varnothing,
 \qquad T(r,j)=(j-1)p+r .
\]
By \eqref{colid}, \eqref{jac} and Lemma~\ref{cover},
\[
 \sigma_1\bo\cdots\bo\sigma_u\mid R_{p,\ldots,p}E .
\]
Frobenius reciprocity and second adjointness
\cite[Lemma 3.2]{APS}, \cite[Theorem 8.15]{FP} give
\[
 \sigma_u\times\cdots\times\sigma_1\onto E\into
 \sigma_1\times\cdots\times\sigma_u .
\]
Dualise the embedding. Since $\sigma_j^\vee=\sigma_{u+1-j}$,
both $E$ and $E^\vee$ are the unique quotient in \eqref{spehdef}.
\end{proof}

\subsection{Cuspidal support and scalar actions}
For a cuspidal Bernstein block $e$ on $G_d$, write $eR_{d,s-d}$
for projection on the first factor. As in Section~\ref{columns},
$\ur$ is the unramified block of $G_1$.

\keep
\begin{lem}[Separation of cuspidal supports]\label{separate}
For $\pi\in\Irr G_s$ outside the principal block there exist $d\ge1$,
a cuspidal $\sigma\in\Irr G_d$ in a block $e\ne\ur$, and
$\pi'\in\Irr G_{s-d}$ such that
\[
 eR_{d,s-d}\pi\onto\sigma\bo\pi',\qquad \pi\into\sigma\times\pi'.
\]
\end{lem}
\begin{proof}
Place a class other than $\ur$ first in the factorisation of
\cite[Theorem 5.8(2)]{MS}. Embed its factor by \cite[Theorem 2.1]{MS}.
For finite-length $V$ reciprocity gives
\[
 \pi\into\sigma\times V
 \ \Longrightarrow\
 0\ne\im(R_{d,s-d}\pi\to\sigma\bo V)\onto\sigma\bo\pi'
 \ \Longrightarrow\ \pi\into\sigma\times\pi' .
\]
Take any simple quotient of the image and use a composition series of $V$.
\end{proof}

\keep
\begin{cor}[Decomposition from a scalar coordinate]\label{rigid}
Let $s>0$ and let $V$ be any smooth $G_s$-module.
The following condition suffices for $V$ to be principal,
\begin{equation}\label{exclude}
 eR_{d,s-d}V=0\qquad(1\le d\le s,\ e\text{ cuspidal},\ e\ne\ur).
\end{equation}
For principal $V$ and $x\in\mathbb R$, one scalar gives a natural
decomposition
\begin{equation}\label{oneend}
 X_1|_{V^I}=Q^{-x}\Id
 \quad\Longrightarrow\quad
 V\simeq\bigoplus_{\lambda\vdash s}E_\lambda(x)\otimes[V]_\lambda .
\end{equation}
If also $X_s|_{V^I}=Q^x\Id$, only $\lambda=(u^p)$ with
$pu=s$, $p-u=2x$ can occur. Then $V$ is a sum of copies of
$\U_{p,u}$, or zero if no such pair exists.
\end{cor}
\begin{proof}
A nonzero nonprincipal component has a simple subquotient by
Lemma~\ref{cyclic}. Exactness and Lemma~\ref{separate} contradict
\eqref{exclude}.

Fix identifications $E_\lambda(x)^I|_{\Ho_s}\simeq[\lambda]$.
By finite Hecke semisimplicity the evaluation map
\[
 \bigoplus_\lambda E_\lambda(x)^I\otimes[V]_\lambda
 \xrightarrow{\sim} V^I,\qquad v\otimes f\longmapsto f(v)
\]
is an $\Ho_s$-isomorphism. It intertwines $X_1$, hence all $X_j$
by the recursion in Lemma~\ref{corner}. Apply \eqref{ig}.
For the second scalar use Lemmas~\ref{corner} and \ref{identify}.
\end{proof}

\subsection{From finite Hecke types to compact multiplicities}
Write $A\preceq B$ for $\ty(A)\subseteq\ty(B)$ on the same group.
Put $N_{p,q}=U_{p,q}\cap C_{p+q}$. In the compact model,
\begin{equation}\label{compactmodel}
 (A\times B)|_{C_{p+q}}\simeq
 \ind_{P_{p,q}\cap C_{p+q}}^{C_{p+q}}
       (A|_{C_p}\bo B|_{C_q}).
\end{equation}

\keep
\begin{lem}[Compact types under induction]\label{monotone}
Let $s=p+q$ and $T$ be a finite-dimensional smooth $C_s$-module.
For arbitrary smooth $A,B$,
\begin{equation}\label{ctest}
 \Hom_{C_s}(T,A\times B)
 \simeq\Hom_{C_p\times C_q}\big(T_{N_{p,q}},A\bo B\big).
\end{equation}
Consequently $\preceq$ is preserved in both variables, and
$A\preceq\R_p$. For the regular factor, after choosing coset representatives,
\begin{equation}\label{regtest}
 \Hom_{C_s}(T,\R_p\times B)
   \simeq\bigoplus_{C_p\backslash G_p}\Hom_{C_q}(T_{N_{p,q}},B).
\end{equation}
For a product of finite-length factors the compact restriction is
unchanged by permutations and individual unramified twists.
\end{lem}
\begin{proof}
Apply reciprocity to \eqref{compactmodel} and take coinvariants on
the source. The right side is nonzero precisely when
\[
 \Hom_{C_p\times C_q}(T_{N_{p,q}},\gamma\bo\tau)\ne0
 \quad\text{for some }(\gamma,\tau)\in\ty(A)\times\ty(B).
\]
Use compact semisimplicity. For \eqref{regtest} put $W=T_{N_{p,q}}$.
Since $\dim W<\infty$, $\Hom(W,-)$ commutes with direct sums. We have
\[
 \R_p|_{C_p}\simeq\bigoplus_{C_p\backslash G_p} C^\infty(C_p),\qquad
 \Hom_{C_p\times C_q}(W,C^\infty(C_p,B))
       \xrightarrow[\operatorname{ev}_1]{\sim}\Hom_{C_q}(W,B).
\]
Here $C^\infty(C_p,B)=C^\infty(C_p)\otimes B$ and the inverse sends
$f$ to $v\mapsto(c\mapsto f(c^{-1}v))$.
Taking $q=0$ and $B=\one_0$ gives $\ty(\R_p)=\Irr C_p$.
For twists use \eqref{compactmodel}. For permutations apply exact
compact restriction to \cite[Proposition 2.6]{MS} and compare
multiplicities.
\end{proof}

For an unramified character $\rho=\alpha^z$ of $D^\times$,
the segment convention of \cite[\S\S5.2 and 7.2]{MS} reads
\begin{equation}\label{segments}
 \nu_\rho=\alpha^f=\nu,\qquad
 Z([a,b]_\rho)=\alpha^z\nu^{(a+b)/2}\quad\text{on }G_{b-a+1}
 \quad(a\le b,\ a,b\in\Z).
\end{equation}
For the first equality see \cite[Example 2.1]{MSu}
(their $\nu,d$ are our $\alpha,f$).
For the second, twist the quotient in \cite[Remark 7.15]{MS} by
$\alpha^{-z}\nu^{-(a+b)/2}$. Its standard module has exponents
\[
 \tfrac{b-a}{2},\ \tfrac{b-a}{2}-1,\ \ldots,\ -\tfrac{b-a}{2},
\]
so its simple quotient is $\one_{b-a+1}$ by \eqref{spehdef}.

For any smooth $C_s$-module $Z$, set $P_s=\C[C_s/I_s]$ and
$T_\lambda=P_s\otimes_{\Ho_s}[\lambda]$. Since
$\Ho_s=\End_{C_s}(P_s)^\op$, adjunction gives
\begin{equation}\label{compacttest}
 \Hom_{C_s}(T_\lambda,Z)\simeq
 \Hom_{\Ho_s}([\lambda],Z^{I_s})=[Z]_\lambda .
\end{equation}
This functor is exact and commutes with direct sums by compact
semisimplicity and $\dim T_\lambda<\infty$. For $s=0$ it is the identity.

For the rest of this subsection $V$ has \emph{finite length} in the
principal block. It is therefore admissible. Put
\[
 f(V)=(\dim[V]_\lambda)_{\lambda\vdash s},\qquad
 m_T(V)=\dim\Hom_{C_s}(T,V),
\]
where $T$ is finite dimensional and smooth over $C_s$.
Regard $f(V)$ as a column. For a composition $\mathbf d$ of $s$ put
$\Pi_{\mathbf d}=\one_{d_1}\times\cdots\times\one_{d_e}$.

\keep
\begin{lem}[A common expansion for compact multiplicities]\label{span}
There are integers $b_{\mathbf d}$, independent of $T$, such that
\[
 m_T(V)=\sum_{\mathbf d\vdash s} b_{\mathbf d}\,m_T(\Pi_{\mathbf d})
 \qquad\text{for every finite-dimensional smooth }C_s\text{-module }T.
\]
\end{lem}
\begin{proof}
For the split multisegment classification see \cite{Zel}.
Over $D$ use \cite[Proposition 9.19, Definition 9.24 and
Theorem 9.36]{MS} over $\C$, as in the triangular argument in
the proof of \cite[Lemma 9.41]{MS}. At each fixed cuspidal support the classes
\[
 [I(\mathfrak m)],\qquad
 I(\mathfrak m)=\mathop{\times}_{\Delta\in\mathfrak m} Z(\Delta),
\]
span by unitriangularity, ordered by the conjugate partition of
the segment lengths. For the sorted lengths $\mathbf d$,
\[
 I(\mathfrak m)|_{C_s}\simeq\Pi_{\mathbf d}|_{C_s}
\]
by \eqref{segments} and Lemma~\ref{monotone}. Add over supports.
\end{proof}

For the complete symmetric functions write $h_{\mathbf d}=\prod_j h_{d_j}$ and $h_0=1$.
On the homogeneous component of degree $s$ define
\[
 \chf(V)=\sum_{\lambda\vdash s}\dim[V]_\lambda\,s_\lambda,\qquad
 L_T(h_{\mathbf d})=\dim T^{C_s\cap P_{\mathbf d}} .
\]
For $L_T$ use the basis indexed by partitions. The rule also holds
for compositions by \eqref{ctest} and Lemma~\ref{monotone}.

\keep
\begin{prop}[Compact restriction and multiplicities]\label{char}
Let $\mathbf K_s=(K_{\lambda,\mathbf d})$ be the Kostka matrix,
$r_T=(\dim T^{C_s\cap P_{\mathbf d}})_{\mathbf d\vdash s}$ a row
and $E_\lambda=E_\lambda(0)$. Then
\begin{align}
 m_T(V)&=L_T(\chf(V))=r_T\mathbf K_s^{-1} f(V),\label{mformula}\\
 V|_{C_s}&\simeq\bigoplus_{\lambda\vdash s}
                   (E_\lambda|_{C_s})^{\oplus\dim[V]_\lambda}
                   \quad\text{noncanonically}.\label{cformula}
\end{align}
In particular, inclusion of finite Hecke supports implies $V\preceq V'$
for two finite-length principal-block modules $V,V'$.
\end{prop}
\begin{proof}
By \eqref{ctest}, \eqref{pier} and Lemma~\ref{cuttable},
\[
 m_T(\Pi_{\mathbf d})=\dim T^{C_s\cap P_{\mathbf d}},\qquad
 \chf(\Pi_{\mathbf d})=h_{\mathbf d}
       =\sum_\lambda K_{\lambda,\mathbf d}s_\lambda .
\]
Apply Lemma~\ref{span} also to $T_\lambda$.
By \eqref{compacttest}, $m_{T_\lambda}(V)=\dim[V]_\lambda$.
Thus the same column $b$ gives
\[
 m_T(V)=r_T b,\qquad f(V)=\mathbf K_s b,\qquad
 b=\mathbf K_s^{-1}f(V)
\]
by Kostka unitriangularity \cite[Ch.~I, \S6]{Mac}.
Since $\chf(E_\lambda)=s_\lambda$, both sides of \eqref{cformula}
have the same multiplicities. Apply compact semisimplicity.
For support inclusion use
\[
 m_T(V)>0\iff
 \exists\lambda:\ \dim[V]_\lambda>0,\quad m_T(E_\lambda)>0 .
\]
This last test compares supports only.
\end{proof}

\section{The upper bounds}\label{bound}
Fix $i\ge0$ and write $Y=\T_i^{n,m}(M)$. The parameters
$h=i+1$, $w=(i+t)_+$, $B_i=(w^h)$ and $r=hw$ are unchanged by
$(n,m)\mapsto(n-s,m-s)$. We prove
\[
 [Y]_\lambda\ne0\quad\Longrightarrow\quad B_i\subseteq\lambda,
 \qquad\qquad Y\preceq Z_i .
\]

\subsection{Finite Hecke types}
\begin{lem}[Projection of a rank]\label{width}
For $j=n-k$, $l=m-k$, after choosing the Pieri multiplicity lines,
\begin{equation}\label{projected}
 [\Tor_i^{G_n}(\tau_k,M)]_\lambda\simeq
 \bigoplus_{\substack{\beta\vdash k\\\lambda/\beta\ \mathrm{horizontal}}}
 H_i\big(G_j,\nu^{-l/2}\otimes [R^G_{k,j}M]_\beta\big) .
\end{equation}
Here $[-]_\beta$ acts on $G_k$. If $[Y]_\lambda\ne0$, there is a $k$ with
\[
 0\le k\le\min(n,m),\qquad i\le n-k,\qquad m-k\le\lambda_1 .
\]
Here $\varnothing_1=0$.
\end{lem}
\begin{proof}
Apply \eqref{pier} to \eqref{layer}. Its block order is $(l,k)$.
The two orders agree by Lemma~\ref{cuttable},
\[
 c^\lambda_{(l),\beta}=c^\lambda_{\beta,(l)}
    =\one_{\{\beta\subseteq\lambda,\ \lambda/\beta\text{ horizontal}\}}.
\]
By \eqref{compacttest} and compact averaging, $[-]_\beta$
commutes with $G_j$-homology.
The long exact sequences for the rank filtration give a
nonzero summand for some $k$. Hence
\[
 i\le\operatorname{cd}(G_j)\le j,\qquad
 l=|\lambda/\beta|\le\lambda_1 .\qedhere
\]
\end{proof}

\keep
\begin{lem}[Reversal of the Hecke coordinates]\label{reverseX}
The isomorphism $\iota_s$ of Lemma~\ref{fourier} preserves $I_s$
over the opposite algebra. On Hecke generators it induces
\[
 T_j\longmapsto T_{s-j},\qquad X_j\longmapsto X_{s+1-j}^{-1}.
\]
It preserves the labels of the finite Hecke types.
\end{lem}
\begin{proof}
Transposition followed by reversal preserves the upper Borel on
reduction. Use $\varpi_D$ also over $D^\op$. Since $t_s$ normalises $I_s$,
\[
 \iota_s(t_j)=t_{s-j}t_s^{-1},\qquad
 A_j\longmapsto A_{s-j}A_s^{-1},\qquad
 X_j\longmapsto A_{s-j}A_{s+1-j}^{-1}.
\]
The braid relations give $T_{w_s}T_j=T_{s-j}T_{w_s}$.
Thus the finite automorphism is inner.
\end{proof}

\keep
\begin{lem}[Restriction of a missing shape]\label{branch}
Suppose $n,m>0$ and every finite shape occurring in
$\T_i^{n-1,m-1}$ contains $B_i$, over both $D$ and $D^\op$.
If $W\simeq[\lambda]\subseteq Y^{I_m}$ and $B_i\not\subseteq\lambda$, then
\[
             (X_1-Q^{-c})W=(X_m-Q^c)W=0 .
\]
\end{lem}
\begin{proof}
Using \eqref{jac}, put
$E=\im\big(\mathcal D_1(M)^{I_1\times I_{m-1}}\to Y^{I_m}\big)$.
By \eqref{ends}, $X_1-Q^{-c}:W\to E$
intertwines $\Ho_{m-1}$ on the last letters.
Any simple constituent $[\beta]$ of the image satisfies
\[
 \underbrace{B_i\subseteq\beta}_{\mathcal D_1(M)}
 \quad\text{and}\quad
 \underbrace{\beta\subseteq\lambda}_{W\text{ by }\eqref{lr}}.
\]
Thus $X_1=Q^{-c}$ on $W$. By Lemma~\ref{reverseX}, repeating
the argument over $D^\op$ gives
$X_m^{-1}=Q^{-c}$ on $W$.
\end{proof}

\keep
\begin{prop}[Rectangle containment]\label{missing}
For every smooth input, $[Y]_\lambda\ne0$ implies
$B_i\subseteq\lambda$.
\end{prop}
\begin{proof}
The cases $w=0$ and $i=0$ follow from the empty diagram and
Lemma~\ref{width}, respectively. For $iw>0$, Lemma~\ref{width} gives $n\ge i$ and $m\ge w$.
Induct on $\min(n,m)$ over $D$ and $D^\op$ together.
By Lemmas~\ref{branch}, \ref{corner} and \ref{width},
\[
 \begin{aligned}
 B_i\not\subseteq\lambda
 &\ \Longrightarrow\ \lambda=(u^p),\quad p-u=2c=1-t,\\
 &\ \Longrightarrow\ u\ge m-k\ge i+t=w,\quad p\ge i+1=h .
 \end{aligned}
\]
This gives $B_i\subseteq\lambda$.
\end{proof}

\subsection{From the principal block to all blocks}
\begin{lem}[Adding boxes]\label{principal}
Fix $\chi=\nu^{1/4}$ on $G_1$. For $B=(w^h)$ of size $r$
and $d\ge r$ set $V(B,d)=\chi^{\times(d-r)}\times\U_{h,w}$.
The empty power is $\one_0$. Then
\begin{equation}\label{model}
 \{\lambda:[V(B,d)]_\lambda\ne0\}=\{\lambda\vdash d:B\subseteq\lambda\}.
\end{equation}
Let $A$ have finite length in the principal block of $H_d$.
If all its shapes contain $B$, then for any smooth $H_q$-module $L$,
\begin{equation}\label{enlarge}
 A\preceq V(B,d),\qquad
 L\times A\preceq\R_{q+d-r}\times\U_{h,w}.
\end{equation}
\end{lem}
\begin{proof}
Start with Lemma~\ref{identify}, or $\one_0$ for $w=0$.
Since $\chi^{I_1}=[(1)]$ over $\Ho_1$, each step adds one box
by \eqref{pier} and \eqref{lr}.
Conversely, remove corners outside $B$ until $B$ remains.
Proposition~\ref{char} gives $A\preceq V(B,d)$. By
Lemma~\ref{monotone},
\[
 L\times A\preceq
 (L\times\chi^{\times(d-r)})\times\U_{h,w}
 \preceq\R_{q+d-r}\times\U_{h,w} .
 \qedhere
\]
\end{proof}

Write a target inertial class as
\[
 \mathfrak s=(\mathfrak t,\ur^d),\quad
 \mathfrak t=([\rho_1],\ldots,[\rho_j]),\quad
 \rho_z\in\Irr G_{s_z}\text{ cuspidal},\quad
 [\rho_z]\ne\ur,\quad \sum_zs_z=m-d .
\]
Here $[\rho]$ denotes the unramified twist class and $d=d(\mathfrak s)$.
Choose the same representative for repeated classes, grouped together.
Set
\begin{equation}\label{blockmodel}
 A_{\mathfrak t}=\rho_1\times\cdots\times\rho_j,\qquad
 W_{i,\mathfrak s}=
 \begin{cases}
 A_{\mathfrak t}\times V(B_i,d)&d\ge r,\\
 0&d<r .
 \end{cases}
\end{equation}
For $\mathfrak t=\varnothing$ use $A_{\varnothing}=\one_0$.
Lemma~\ref{monotone} makes the compact restriction independent of
these choices.

\keep
\begin{lem}[Removing a cuspidal factor]\label{remove}
Let $S$ be a simple subquotient of $Y$ outside the principal block.
There exist $1\le s\le\min(n,m)$ and $\sigma,S'$ as in
Lemma~\ref{separate}, with
\[
 S\into\sigma\times S',\qquad
 S'\ \text{a subquotient of }\T_i^{n-s,m-s}(R^G_{s,n-s}M)
 \quad\text{over }H_{m-s}.
\]
If $S$ has class $\mathfrak s$, the class $\mathfrak s'$ of $S'$
is obtained by deleting one occurrence of $[\sigma]$ from
$\mathfrak t$. In particular $d(\mathfrak s')=d(\mathfrak s)$.
\end{lem}
\begin{proof}
For the block $e$ of $\sigma$, reciprocity and \eqref{peel} give
\[
 eR^H_{s,m-s}S\onto\sigma\bo S',\qquad
 eR^H_{s,m-s}Y\simeq e\mathcal D_s(M).
\]
Jacquet restriction and $e$ are exact. Thus $\mathcal D_s(M)\ne0$, so $s\le n$.
Forget the $H_s$-action and take a line in $\sigma$.
The class follows from $S\into\sigma\times S'$ and uniqueness of
cuspidal support \cite[Theorem 2.1]{MS}.
\end{proof}

\keep
\begin{prop}[Compact support in a target block]\label{major}
For every smooth input $M$,
\begin{equation}\label{blockupper}
 e_{\mathfrak s}Y\preceq W_{i,\mathfrak s}\preceq Z_i .
\end{equation}
Hence $Y\preceq Z_i$ and
\begin{equation}\label{vanish}
       r>m\quad\Longrightarrow\quad\T_i^{n,m}=0 .
\end{equation}
\end{prop}
\begin{proof}
For $d\ge r$ apply \eqref{enlarge} with
$L=A_{\mathfrak t}$ and $A=V(B_i,d)$, using \eqref{model}.
This gives the second inclusion. For $d<r$ its left side is zero.

By Lemma~\ref{cyclic} it suffices to bound each simple subquotient
$S$ of $e_{\mathfrak s}Y$. Induct on $j=|\mathfrak t|$.
For $j=0$, Lemma~\ref{cover} and Proposition~\ref{missing} give
\[
 \varnothing\ne\{\lambda:[S]_\lambda\ne0\}
 \subseteq\{\lambda:[Y]_\lambda\ne0\}
 \subseteq\{\lambda:B_i\subseteq\lambda\}.
\]
Hence $r\le m=d$ and $S\preceq V(B_i,d)=W_{i,\mathfrak s}$
by \eqref{enlarge}.

For $j>0$ use Lemma~\ref{remove}. Since $(d,t)$ is unchanged,
\[
 0\ne S'\preceq W_{i,\mathfrak s'}\quad\Longrightarrow\quad d\ge r
\]
by induction.
By Lemma~\ref{monotone},
\[
 S\preceq\sigma\times S'\preceq\sigma\times W_{i,\mathfrak s'}
 \preceq W_{i,\mathfrak s} .
\]
Sum over blocks and use compact semisimplicity.
\end{proof}

\keep
\begin{lem}[Area and smaller pairs]\label{area}
For $n,m\ge0$,
\[
         r\le m \ \Longleftrightarrow\
         i(i+t+1)\le n \ \Longleftrightarrow\ i\le P(n,m).
\]
At a jump $n=ab$, $m=(a+1)(b-1)$ we have $P(n,m)=a$ and
\eqref{prior} holds for $i=a$.
\end{lem}
\begin{proof}
The area $r=(i+1)(i+t)_+$ is nondecreasing in $i$ and
\[
 \begin{cases}
 r-m=i(i+t+1)-n,&i+t\ge0,\\
 r=0,\quad i(i+t+1)\le0,&i+t<0.
 \end{cases}
\]
At $i=a$ one has $w=b-1$ and $r=m$.
The next area is $(a+2)b>m$. For each smaller pair the same
area $m$ exceeds $m-s$. Apply \eqref{vanish}.
\end{proof}

\keep
\begin{cor}[The target multiplicity space]\label{target}
At a jump put $\lambda=((b-1)^{a+1})$, empty for $b=1$.
Naturally in every smooth $M$,
\begin{equation}\label{oneoutput}
 Y_M:=\T_a^{n,m}(M)\simeq\U_{a+1,b-1}\otimes[Y_M]_\lambda .
\end{equation}
\end{cor}
\begin{proof}
For $b=1$ this is the identity. Otherwise $r=m$ and $B_a=\lambda$.
By \eqref{blockupper} and Proposition~\ref{missing},
\[
 e_{\mathfrak s}Y_M\ne0\ \Longrightarrow\ d(\mathfrak s)=m,\qquad
 [Y_M]_\gamma\ne0\ \Longrightarrow\ \lambda\subseteq\gamma\vdash m
                                  \ \Longrightarrow\ \gamma=\lambda .
\]
Here $V\preceq0$ forces $V=0$ by restriction to $C_m$.
Thus $Y_M$ is principal. By Lemma~\ref{area} and \eqref{ends},
\[
 \mathcal D_1(M)=0\quad\Longrightarrow\quad
 R^H_{1,m-1}Y_M\into L_a(M)\quad\Longrightarrow\quad
 X_1|_{Y_M^{I_m}}=Q^{-c}\Id
\]
by \eqref{jac}. Now $2c=(a+1)-(b-1)$.
Apply \eqref{oneend} and Lemma~\ref{identify}.
\end{proof}

\section{The unique rank at a jump}\label{one}
Throughout this section put
\begin{equation}\label{shapedata}
 \begin{gathered}
 a\ge1,\quad u=b-1\ge0,\quad n=a(u+1),\quad m=(a+1)u,\\
 \mu=((u+1)^a),\qquad \lambda=(u^{a+1}),\qquad
 \rho=(u^a),\qquad S=\U_{a,u+1},\qquad U=\U_{a+1,u}.
 \end{gathered}
\end{equation}
Put $Y_M=\T_a^{n,m}(M)$ and $Y=Y_S$.
For $u=0$ read $\lambda=\rho=\varnothing$ and $U=\one_0$.
We compute $[Y]_\lambda$, represent $M\mapsto[Y_M]_\lambda$,
and recover $Y_M$ by evaluation.

\Needspace{21\baselineskip}
\subsection{The intersection and the column}

\keep
\begin{lem}[The intersection and the last column]\label{onlyrank}
In \eqref{projected} with input $S$ and shape $\lambda$, a nonzero
summand requires
\[
 \beta=\rho,\qquad k=au,\qquad j=a,\qquad l=u .
\]
Moreover,
\begin{equation}\label{lastcolumn}
                   [R_{au,a}S]_\rho\simeq\nu^{u/2}\St_a .
\end{equation}
\end{lem}
\begin{proof}
The geometric lemma \cite[2.12]{BZ}, \cite[\S2.4.3]{MS}
puts $[R_{k,j}S]_\beta$ in the principal block of $G_j$.
If nonzero, its $I_j$-invariants are nonzero. Equations
\eqref{jac}, \eqref{restrict} and \eqref{projected} force
\[
 \begin{aligned}
 \beta\subseteq\mu\cap\lambda=\rho&\quad\Longrightarrow\quad k\le au,\\
 \lambda/\beta\text{ horizontal}&\quad\Longrightarrow\quad k\ge m-u=au .
 \end{aligned}
\]
Thus $\beta=\rho$ and $\mu/\rho=D_{a,u+1}$. In \eqref{colid} the
twist is
\[
 \frac{a-u-1}{2}+(u+1)-\frac{a+1}{2}=\frac u2 .
\]
Apply Lemma~\ref{cover}, also for $u=0$.
\end{proof}

For later use let $d>0$ and let $v_J$ be the generalised Steinberg
representation of $G_d$ associated to $J\subseteq\Delta$, the set of
relative simple roots. Thus $v_\Delta=\one_d$ and $v_\varnothing=\St_d$.
By \eqref{dualTor} and \cite[Corollary 2]{Orl} with split central rank one,
\begin{equation}\label{orl}
 \dim H_i(G_d,v_J^\vee)
 =\dim\Ext^i_{G_d}(\one_d,v_J)
 =\begin{cases}
  1&i=|\Delta\setminus J|,\ |\Delta\setminus J|+1,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}

\keep
\begin{prop}[Two adjacent degrees]\label{twodeg}
For the data \eqref{shapedata},
\begin{equation}\label{multiplicity}
 [\T_i^{n,m}(S)]_\lambda\simeq H_i(G_a,\St_a),\qquad
 \dim[\T_i^{n,m}(S)]_\lambda=
 \begin{cases}1&i=a-1,\ a,\\0&\text{otherwise}.\end{cases}
\end{equation}
In particular, $\T_a^{n,m}(S)\simeq U$.
\end{prop}
\begin{proof}
By Lemma~\ref{onlyrank}, after projection to $\lambda$ all layers
except $k=au$ vanish in every degree. The filtration therefore gives
\[
 \begin{aligned}
 [\T_i^{n,m}(S)]_\lambda
 &\simeq[\Tor_i^{G_n}(\tau_{au},S)]_\lambda\\
 &\simeq H_i(G_a,\nu^{-u/2}\otimes[R_{au,a}S]_\rho)
 \simeq H_i(G_a,\St_a).
 \end{aligned}
\]
Here we used \eqref{projected} and \eqref{lastcolumn}.
Take $J=\varnothing$ in \eqref{orl}.
Substitute $\dim[Y]_\lambda=1$ in \eqref{oneoutput}.
\end{proof}

\Needspace{18\baselineskip}
\subsection{One multiplicity space determines the lift}
Put $G=G_n$ and use \eqref{compacttest},
\[
 F(Z)=[Z]_\lambda,\qquad W=\omega_{T_\lambda},\qquad B=D_a(W).
\]
Thus $\dim F(Y)=1$ by Proposition~\ref{twodeg}.

\keep
\begin{lem}[The source of the multiplicity space]\label{testB}
Naturally in $M$,
\begin{equation}\label{repLine}
             \Hom_G(B,M)\simeq F(Y_M).
\end{equation}
Moreover $B\simeq S$.
\end{lem}
\begin{proof}
Lemma~\ref{area} and \eqref{vanish} give $\T_{>a}^{n,m}=0$.
Apply \eqref{compactrep} with $F=F_{T_\lambda}$.

For $P=LN_P$, let $e$ project to a block on a Levi factor.
Put $J=eR_P B$. For $N=eN$ reciprocity gives
\[
 \Phi_N:\Hom_L(J,N)\simeq\Hom_G(B,i_P^G N)
                 \simeq F(Y_{i_P^G N})=:A(N).
\]
For $z$ in the centre of the projected category, naturality gives
\[
 \Phi_J(z_J)=A(z_J)\Phi_J(\Id_J).
\]
Thus $A=0$ forces $J=0$, and $A(z_N)=c\,\Id$ for all $N$
forces $z_J=c\,\Id_J$.

Write $J_d=R^G_{d,n-d}B$ and $J'=R^G_{n-1,1}B$.
Lemma~\ref{area} gives \eqref{prior}. Apply the preceding test to
Corollary~\ref{input} and the uniformiser action of Lemma~\ref{line},
\[
 \begin{aligned}
 eJ_d&=0 &&(1\le d\le n,\ e\text{ cuspidal},\ e\ne\ur),\\
 e_{\rm last}J'&=0 &&(e\ne\ur\text{ on }G_1),\\
 J_1(\varpi_D,1)&=Q^{b_0}\Id,& J'(1,\varpi_D)&=Q^{-b_0}\Id .
 \end{aligned}
\]
The end characters are therefore $(\nu^{-b_0},\nu^{b_0})$.
By \eqref{jac} the coordinates on $B^{I_n}$ are
$(X_1,X_n)=(Q^{b_0},Q^{-b_0})$. Since $-2b_0=a-b$,
Corollary~\ref{rigid} gives
\[
 B\simeq S^{(\mathcal I)},\qquad \dim\Hom_G(B,S)=\dim F(Y)=1.
\]
The coordinate projections are linearly independent, so
$0<|\mathcal I|\le1$.
\end{proof}

\keep
\begin{lem}[Evaluation]\label{evaluation}
For every smooth $M$ the natural $H_m$-map
\begin{equation}\label{ev}
 \Hom_G(S,M)\otimes Y\longrightarrow Y_M,\qquad
 f\otimes y\longmapsto\T_a^{n,m}(f)y
\end{equation}
is an isomorphism.
\end{lem}
\begin{proof}
By \eqref{oneoutput} and \eqref{repLine} the map is, up to
interchange of tensor factors, $1_U$ tensored with
\[
 \Hom_G(S,M)\otimes\Hom_G(B,S)\longrightarrow\Hom_G(B,M),
 \qquad f\otimes p\longmapsto f\circ p .
\]
Indeed both identifications are natural in $M$.
By Lemma~\ref{testB} and Schur's lemma any nonzero $p$ spans the
second factor and is invertible. Precomposition with $p$ is bijective.
\end{proof}

\Needspace{17\baselineskip}
\subsection{Compact levels and smooth vectors in Ext}
For compact open $K\subseteq H_m$ put $W_K=\omega^K$ and
$B_K=D_a(W_K)$. Write $\operatorname{add}(S)$ for the finite sums
of $S$, including zero.

\begin{lem}[Representing objects and their maps]\label{transition}
There are canonical identifications
\begin{equation}\label{repS}
 B_K\simeq S\otimes(Y^K)^*\in\operatorname{add}(S),
 \qquad \dim Y^K=\dim U^K<\infty.
\end{equation}
For any $G$-map $u:W_K\to W_L$, write
$u_S=\Tor_a^G(u,S):Y^K\to Y^L$. Then
\begin{equation}\label{ord}
 D_a(u):B_L\longrightarrow B_K,\qquad D_a(u)=1_S\otimes u_S^* .
\end{equation}
\end{lem}
\begin{proof}
Apply \eqref{compactrep} with $F=(-)^K$ and use Lemma~\ref{evaluation},
\[
 \begin{aligned}
 \Hom_G(B_K,M)&\simeq\Tor_a^G(W_K,M)\simeq Y_M^K\\
 &\simeq\Hom_G(S,M)\otimes Y^K
 \simeq\Hom_G(S\otimes(Y^K)^*,M).
 \end{aligned}
\]
The last map sends $f\otimes y$ to
$j_K(f,y):s\otimes\ell\mapsto\ell(y)f(s)$.
It is invertible since $Y\simeq U$ is admissible.
Yoneda gives \eqref{repS}. For $f:S\to M$ and $y\in Y^K$,
\[
 \Tor_a^G(u,M)\Tor_a^G(W_K,f)y
       =\Tor_a^G(W_L,f)u_S y .
\]
This is $1\otimes u_S$ in tensor coordinates. For $\ell\in(Y^L)^*$,
\[
 j_K(f,y)(s\otimes u_S^*\ell)=\ell(u_Sy)f(s)
      =j_L(f,u_Sy)(s\otimes\ell).
\]
Thus precomposition gives \eqref{ord}.
\end{proof}

\keep
\begin{proof}[Proof of Theorem~\ref{jump}]
Lemma~\ref{area} gives $P(n,m)=a$. Compose \eqref{ev} with
$Y\simeq U$ from Proposition~\ref{twodeg} to obtain \eqref{mainhom}.
Naturality at $\Id_S$ leaves precisely the choice of a nonzero
element of $\Hom_{H_m}(Y,U)\simeq\C$.

Put $V_X=(S\otimes X)_G$. By \cite[p.~14, proof of Lemma 5.14]{APS},
\eqref{top} and \eqref{repS},
\[
 \Ext_G^a(\omega,X)^K\simeq\Ext_G^a(W_K,X)
 \simeq(B_K\otimes X)_G\simeq V_X\otimes(Y^K)^* .
\]
Restriction has inverse pullback by averaging.
For $K'\subseteq K$, $e_Ke_{K'}=e_K$. Thus inclusion is pullback by
$e_K:W_{K'}\to W_K$. By \eqref{ord} the corresponding maps are
\[
 \begin{aligned}
 (Y^K)^*&\longrightarrow(Y^{K'})^*,& \ell&\longmapsto\ell\circ e_K,\\
 (Y^K)^*&\longrightarrow(Y^{hKh^{-1}})^*,& \ell&\longmapsto\ell\circ h^{-1}.
 \end{aligned}
\]
The second line uses $h^{-1}:W_{hKh^{-1}}\to W_K$.
Since $\ell\mapsto\ell\circ e_K$ identifies $(Y^K)^*$ with
$(Y^\vee)^K$, passage to the union gives \eqref{mainext}.

For admissible $X$, \eqref{dualTor} gives $V_X^*=\Hom_G(S,X^\vee)$.
This is finite dimensional since $S$ is cyclic and $X^\vee$
admissible. Dualise once more.
\end{proof}

\Needspace{16\baselineskip}
\section{Realisation at every level}\label{realise}
\subsection{A simple lift in each block}
Assume $r\le m$. Set $q=m-r$ and $n_0=n-q=r-t$.

\begin{lem}[The starting pair]\label{initial}
There is a simple $G_{n_0}$-module $M_*$ in the principal block with
\begin{equation}\label{seed}
                 \T_i^{n_0,r}(M_*)\simeq\U_{h,w}.
\end{equation}
One may take
\[
 M_*=
 \begin{cases}
  \U_{i,w+1} & i>0,\ w>0,\\
  \one_0 & n_0=0,\\
  v_J^\vee,\quad|\Delta\setminus J|=\min(i,n_0-1)
                          & w=0,\ n_0>0 .
 \end{cases}
\]
\end{lem}
\begin{proof}
For $w>0$, $(n_0,r)=(i(w+1),(i+1)w)$.
Use Theorem~\ref{jump} if $i>0$, and $\omega_{0,r}=\one_r=\U_{1,r}$
if $i=0$. For $w=0$ one has $r=0$ and $0\le i\le n_0=-t$.
If $n_0=0$ this gives $\one_0$. Otherwise \eqref{orl} gives
\[
 \T_i^{n_0,0}(v_J^\vee)=H_i(G_{n_0},v_J^\vee)\simeq\C=\U_{h,0}.
\]
By \cite[Theorem 1.1]{Cas81} and \cite[\S1]{Orl}, $v_J$ is a
simple subquotient of unnormalised minimal induction of $\one$.
\end{proof}

\keep
\begin{lem}[Separating the cuspidal lines]\label{quarter}
For $k\ge0$ and $L=M_*$ or $\U_{h,w}$, the product
$\chi^{\times k}\times L$ is simple in the principal block.
For every $\mathfrak t$ in \eqref{blockmodel},
$A_{\mathfrak t}\times\chi^{\times k}\times L$ is simple.
\end{lem}
\begin{proof}
Equal singleton segments are unlinked. Thus $\rho^{\times l}$
is simple for any cuspidal $\rho$ by \cite[Theorem 7.24]{MS}.
By \eqref{spehdef} and \cite[\S1]{Orl} the nonempty supports
in \eqref{seed} have exponents
\[
 \begin{array}{ll}
 \U_{a,b}:&
 \displaystyle\frac{b+1-2j}{2}+\frac{a+1-2l}{2}
       \in\frac{a+b-2}{2}+\Z,\quad 1\le j\le b,\quad 1\le l\le a,\\[4pt]
 v_J^\vee:&\displaystyle\frac{n_0-1}{2}+\Z .
 \end{array}
\]
By \eqref{segments} and \cite[(5.8) and Proposition 5.9]{MS},
\[
 (1/4+\Z)\cap\tfrac12\Z=\varnothing
 \quad\Longrightarrow\quad \chi^{\times k}\times L\text{ is simple}.
\]
A rank-zero factor is the identity.
Apply \cite[Theorem 5.8]{MS} to the distinct inertial classes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{simultaneous}]
Proposition~\ref{major} gives vanishing for $d<r$.
For $d\ge r$ put
\[
 M_{i,\mathfrak s}=A_{\mathfrak t}\times\chi^{\times(d-r)}\times M_*,
 \qquad (m-d)+(d-r)+n_0=n .
\]
No factor of $A_{\mathfrak t}$ belongs to $\ur$, and
$1/4\ne-(1+t)/2$. Since $t$ is unchanged, iteration of
\eqref{transport} from \eqref{seed} gives
\[
 \T_i^{n,m}(M_{i,\mathfrak s})\simeq
 A_{\mathfrak t}\times\chi^{\times(d-r)}\times\U_{h,w}=W_{i,\mathfrak s}.
\]
Both modules are simple by Lemma~\ref{quarter}. The target has
class $\mathfrak s$, so this input attains the bound \eqref{blockupper}.
Finally, by Lemma~\ref{area},
\[
 \begin{aligned}
 \ell>n &\ \Longrightarrow\ r\ge w\ge m-n>d,\\
 \ell\le n &\ \Longrightarrow\ d-(n-\ell)=t,\qquad
      r\le d\iff i\le P(n-\ell,d).
 \end{aligned}\qedhere
\]
\end{proof}

\keep
\begin{lem}[The regular factor]\label{regularfactor}
If $r\le m$,
\[
 \ty(Z_i)=\bigcup_{\mathfrak s:\ d(\mathfrak s)\ge r}
                   \ty(W_{i,\mathfrak s}).
\]
\end{lem}
\begin{proof}
By \eqref{blockupper} it suffices to prove $\subseteq$.
Let $\gamma\in\Irr C_q$. By Lemma~\ref{cyclic} and
\cite[Theorem 2.1]{MS} there are cuspidal factors of total rank $q$ with
\[
 \cind_{C_q}^{H_q}\gamma\onto S\into\sigma_1\times\cdots\times\sigma_l,
 \qquad \gamma\in\ty(S).
\]
Let $k$ count the unramified rank-one factors and $\mathfrak t$
record the others. By Lemma~\ref{monotone},
\[
 \gamma\in\ty(A_{\mathfrak t}\times\chi^{\times k}),\qquad
 \mathfrak s=(\mathfrak t,\ur^{k+r}).
\]
Apply \eqref{ctest} to $\R_q\times\U_{h,w}$ one pair of Levi
types at a time. Empty products cover $q=0$.
\end{proof}

\subsection{Proofs of the dimension and support formulas}
\begin{proof}[Proof of Theorem~\ref{types}]
\emph{Occurrence.} If $r>m$, apply \eqref{vanish}. Otherwise put
$Y_M=\T_i^{n,m}(M)$. By \eqref{blockupper}, \eqref{blocktypes} and Lemma~\ref{regularfactor},
\[
 \bigcup_{M\ \mathrm{smooth}}\ty(Y_M)
 \subseteq\ty(Z_i)
 =\bigcup_{d(\mathfrak s)\ge r}\ty(W_{i,\mathfrak s})
 \subseteq\bigcup_{M\ \mathrm{simple}}\ty(Y_M).
\]
For \eqref{shapes} combine Proposition~\ref{missing} with
\eqref{model} for $W_{i,\mathfrak s_0}=V(B_i,m)$.

\emph{Nesting.} Use primes for degree $i+1$. For $r'>m$,
$Z_{i+1}=0$. Otherwise $B_i\subseteq B_{i+1}$ and
\eqref{enlarge} applied to $\U_{h',w'}$ gives
\[
 Z_{i+1}=\R_{m-r'}\times\U_{h',w'}
       \preceq\R_{m-r}\times\U_{h,w}=Z_i
\]
by Lemma~\ref{identify} and the empty-shape convention.

\emph{Levels.} With $T_K$ as in \eqref{permtest}, \eqref{alltypes} gives
\[
 \exists M\in\Irr G_n:\T_i^{n,m}(M)^K\ne0
   \iff\exists\tau\in\ty(Z_i):\tau^K\ne0\iff Z_i^K\ne0 .
\]
Apply \eqref{detectK}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dimension}]
By \eqref{shapes} and Lemma~\ref{area},
\[
 \exists M:\T_i^{n,m}(M)^{I_m}\ne0
       \ \Longleftrightarrow\ r\le m
       \ \Longleftrightarrow\ i\le P(n,m).
\]
For $K\subseteq I_m$, \eqref{detectK}, \eqref{sup} and
\eqref{vanish} give
\[
 P(n,m)=\pd_{G_n}\omega^{I_m}\le\pd_{G_n}\omega^K
      \le\pd_{G_n}\omega\le P(n,m).
\]
Test $i=1$ for projectivity and solve $i(i+1)\le n$ for $m=n$.
\end{proof}

\subsection{A finite test at any compact level}
Let $T$ be a finite-dimensional smooth module over $C_m$.
For $r\le m$ put $q=m-r$ and $W=T_{N_{q,r}}$, viewed as a
$C_r$-module by forgetting $C_q$. Define
\[
 c_i(T)=
 \begin{cases}
 \dim\Hom_{C_r}(W,\U_{h,w})& r\le m,\\
 0&r>m.
 \end{cases}
\]
For $r\le m$, \eqref{regtest} gives
\begin{equation}\label{ctau}
 \Hom_{C_m}(T,Z_i)\simeq
 \bigoplus_{C_q\backslash H_q}\Hom_{C_r}(W,\U_{h,w}).
\end{equation}
Thus $c_i(T)$ measures one summand. For $q>0$ the valuation of the
reduced norm distinguishes infinitely many cosets. For $q=0$ there
is just one coset.

For a composition $\mathbf d$ of $r$, define the compact subgroup
\begin{equation}\label{Jflag}
 J(q;\mathbf d)=
 \left\{\begin{pmatrix}1_q&z\\0&g\end{pmatrix}:
        z\in M_{q,r}(\oo),\quad g\in C_r\cap P_{\mathbf d}\right\}.
\end{equation}
Allow zero parts by deleting them. For $r=0$ take $J(m;\varnothing)=1$.

\keep
\begin{prop}[Compact types and double cosets]\label{cosettest}
For $T$ as above,
\[
 \omega_T\ne0\iff c_0(T)>0,\qquad
 \pd_{G_n}\omega_T=\max\{i:c_i(T)>0\}\quad(\omega_T\ne0).
\]
For $r\le m$ put
\[
 \mathbf d(\sigma)=(w-j+\sigma(j))_{j=1}^h,\qquad
 \Sigma=\{\sigma\in S_h:\mathbf d(\sigma)\ge0\}.
\]
Then
\begin{equation}\label{signedT}
 c_i(T)=\sum_{\sigma\in\Sigma}\sgn(\sigma)
                     \dim T^{J(q;\mathbf d(\sigma))}.
\end{equation}
Conjugate $K$ into $C_m$ and put
\begin{equation}\label{counter}
 b_i(K)=\sum_{\sigma\in\Sigma}\sgn(\sigma)
             \#\big(K\backslash C_m/J(m-r;\mathbf d(\sigma))\big).
\end{equation}
Then
\[
 \pd_{G_n}\omega^K=\max\{0\le i\le P(n,m):b_i(K)>0\}.
\]
At a jump $b_a(K)=\dim\U_{a+1,b-1}^K$.
All counts may be taken modulo $\pr^d$ if $C_m(d)\subseteq K$.
\end{prop}
\begin{proof}
By \eqref{ctau}, \eqref{alltypes} and \eqref{levelTor},
\[
 c_i(T)>0\iff\exists M\in\Irr G_n:\Tor_i^{G_n}(\omega_T,M)\ne0 .
\]
Use \eqref{detectT} and the interval assertion of Theorem~\ref{types}.

Averaging identifies $W$ with $T^{N_{q,r}}$, so
$L_W(h_{\mathbf d})=\dim T^{J(q;\mathbf d)}$.
By \eqref{mformula}, Lemma~\ref{identify} and Jacobi--Trudi
\cite[Ch.~I, (3.4)]{Mac},
\[
 c_i(T)=L_W(s_{(w^h)})=
 L_W\big(\det(h_{w-j+k})_{1\le j,k\le h}\big).
\]
Expand before applying $L_W$, with $h_d=0$ for $d<0$.
For $w=0$ only the identity contributes.

For $T=T_K$ use \eqref{permtest} and
\[
 \dim T^J=\#(J\backslash C_m/K)=\#(K\backslash C_m/J).
\]
Use Lemma~\ref{area}. At a jump $q=0$, so $W=T$.
For reduction $\rho_d$ only $\ker\rho_d\subseteq K$ is needed,
since $\rho_d^{-1}(\rho_d(K)\rho_d(g)\rho_d(J))=KgJ$.
\end{proof}

\keep
\begin{exmp}[A symplectic subgroup]\label{symp}
Let $n=m=4$, $k=\oo/\pr$, $V=k^4$ symplectic and
$K\subseteq C_4$ the preimage of $\mathrm{Sp}(V)$.
For $i=1$ one has $(h,w,q)=(2,1,2)$. Before taking symplectic
orbits the two spaces in
\eqref{counter} are related by
\[
 \underbrace{(x,y,\ell)}_{\mathbf d=(1,1)}\longmapsto
 \underbrace{(x,y)}_{\mathbf d=(2)},\qquad
 A=kx\oplus ky,\quad \ell\in\mathbf P(V/A).
\]
Here $(x,y)$ is an ordered basis of $A$. By Witt's lemma \cite[Theorem 3.4]{SW}, the basis
orbits are indexed by $\langle x,y\rangle\in k$.
\[
 \begin{array}{c|c|c|c}
 \langle x,y\rangle&V/A&\text{basis orbits}&
          \text{line orbits per basis orbit}\\\hline
 \ne0 & A^\perp& Q-1&1\\
 0 & A^*&1&Q+1
 \end{array}
\]
The pointwise stabiliser of $A$ acts through $\mathrm{Sp}(A^\perp)$
in the first row and trivially on $A^*$ in the second. Hence
\[
 b_1(K)=(Q-1)+(Q+1)-Q=Q,\qquad \pd_{G_4}\omega^K=1 .
\]
Forgetting the basis would give $2-2=0$, since the stabiliser of a
Lagrangian induces $\GL(A)$ on it by Witt's lemma.
\end{exmp}

\Needspace{16\baselineskip}
\subsection{Parahoric invariants}
\begin{lem}[A rectangle and a parahoric]\label{capacity}
Let $B=(w^h)$ with $h\ge1$, $w\ge0$, and let $\mathbf d$ be a
composition of $m$ (empty if $m=0$). Then
\[
 \exists\lambda\vdash m:\ B\subseteq\lambda,\
  \Hom_{\bigotimes_j\Ho_{d_j}}(\one,[\lambda])\ne0
 \quad\Longleftrightarrow\quad
 hw\le\sum_j\min(d_j,w).
\]
\end{lem}
\begin{proof}
By \eqref{lr} we may sort $\mathbf d$ decreasingly.
Young's rule and Kostka positivity
\cite[Ch.~I, \S\S6--7]{Mac}, \cite[pp.~157--158]{JV} give
\[
 \dim\Hom_{\bigotimes_j\Ho_{d_j}}(\one,[\lambda])
   =K_{\lambda,\mathbf d}>0\iff\lambda\unrhd\mathbf d .
\]
If $hw>m$ both sides fail. Otherwise
$\lambda_*=(m-(h-1)w,w^{h-1})$ dominates every candidate,
since its tail below row $k\ge1$ has the minimum size $(h-k)_+w$.
Hence
\[
 \lambda_*\unrhd\mathbf d
 \ \Longleftrightarrow\
 hw\le\min_{k\ge0}\left(kw+\sum_{j>k}d_j\right)
      =\sum_j\min(d_j,w).
\]
Take $k=\#\{j:d_j>w\}$ for equality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{para}]
After conjugation $I_m\subseteq K_{\mathbf d}$. Projecting $Y^{I_m}$
onto the trivial representation of each finite block gives
\begin{equation}\label{paraeval}
 Y^{K_{\mathbf d}}\simeq
 \bigoplus_{\lambda\vdash m}
 \Hom_{\bigotimes_j\Ho_{d_j}}(\one,[\lambda])\otimes[Y]_\lambda .
\end{equation}
Apply \eqref{shapes}, Lemma~\ref{capacity} and \eqref{detectK}.
For $m>0$ and one block, $i>0$ requires $w=0$, or $i\le n-m$.
Use $\omega^{C_m}\mid\omega^K$ after conjugation.
For $m=0$ use $P(n,0)=n$.
\end{proof}

\subsection{When one input suffices for all compact types}
\begin{proof}[Proof of Corollary~\ref{globalinput}]
In the principal block $W_i=V(B_i,m)$. Apply \eqref{model}
and Lemma~\ref{capacity}. If $r=m$, then $W_i=Z_i$.

Suppose $q=m-r>0$. Put $z_s=-1_s$ and $z_0=1$.
By \eqref{osc}, Lemma~\ref{central} and Schur's lemma,
\[
 M\in\Irr G_n\quad\Longrightarrow\quad
 z_m|_{\T_i^{n,m}(M)}=\T_i^{n,m}\big(M(z_n^{-1})\big)=\pm\Id .
\]
Choose a compact open $L\subseteq C_q$ missing $z_q$.
By \eqref{spehdef} and \eqref{compactmodel},
\[
 0\ne\one_L\pm\one_{z_qL}\in\R_q^\pm,\qquad z_r|_{\U_{h,w}}=1
 \quad\Longrightarrow\quad Z_i^\pm=\R_q^\pm\times\U_{h,w}\ne0 .
\]
Hence $\ty(Z_i)$ contains types of both signs.
\end{proof}

\section{Examples}\label{examples}
\subsection{Compact types beyond Iwahori invariants}
Put $R=\oo/\pr^2$, $k_D=\oo/\pr$ and $\mathfrak m=\pr/\pr^2$.
The points of $\mathbf P^1(R)$ are the free rank-one right
summands of $R^2$.

\begin{exmp}[A level-two multiplicity]\label{noniw}
Set $A=\C[\mathbf P^1(k_D)]$ and embed it by pullback under
reduction. Put $\tau=\C[\mathbf P^1(R)]/A$. The stabiliser of
$(1,0)R$ has three orbits, represented in the two affine charts by
\[
 \{(1,0)\},\quad
 \{(1,y):0\ne y\in\mathfrak m\},\quad
 \{(x,1):x\in R\},
\]
since units act transitively on $\mathfrak m\setminus\{0\}$.
For $B=C_2\cap P_{1,1}$ the orbit counts are
\[
 \begin{array}{c|cc|c}
 J&\#(J\backslash\mathbf P^1(R))&\#(J\backslash\mathbf P^1(k_D))&
      \dim\tau^J\\\hline
 B&3&2&1\\
 I_2&2&2&0
 \end{array}
\]
Indeed the lower unipotents with entry in $\mathfrak m$ join the
first two $B$-orbits. By transitivity and compact semisimplicity,
\[
 \dim\End_{C_2}(\tau)+2\dim\Hom_{C_2}(A,\tau)=3-2=1.
\]
Since $\dim\tau=(Q^2+Q)-(Q+1)=Q^2-1>0$, $\tau$ is simple.
Hence for $V$ of finite length in the principal block of $G_2$,
\[
 m_\tau(V)=(0,1)\begin{pmatrix}1&1\\0&1\end{pmatrix}^{-1}
 \binom{\dim[V]_{(2)}}{\dim[V]_{(1,1)}}=\dim[V]_{(1,1)}
\]
by \eqref{mformula}. In particular $m_\tau(\St_2)=1$.
\end{exmp}

\keep
\begin{exmp}[Equal reductions, different dimensions]\label{equalred}
Take $F=\mathbb Q_2$, $E/F$ unramified quadratic and
$D=E\oplus E\Pi$, with $\Pi^2=2$ and $\Pi x=\bar x\Pi$ for $x\in E$.
For $x+y\Pi\ne0$, parity gives
\[
 v_F(N_{E/F}(x)-2N_{E/F}(y))=\min(2v_E(x),1+2v_E(y)).
\]
Hence $D$ is division, $\oo=\mathfrak o_E\oplus\mathfrak o_E\Pi$ and
\[
 R=\mathbb F_4\oplus\mathbb F_4\Pi,\qquad
 \Pi^2=0,\qquad \Pi x=x^2\Pi\quad(x\in\mathbb F_4).
\]
Let $K$ be the preimage of $\GL_2(\mathbb F_4)$ under reduction
modulo $\pr^2$. Modulo $\pr$ the images of $K$ and $C_2$ coincide.
For a primitive column $z=(x+u\Pi,y+v\Pi)^t$ put $\Delta(z)=xv-yu$.
Write $z=X+U\Pi$. For $g\in\GL_2(\mathbb F_4)$ and
$t=t_0+t_1\Pi\in R^\times$,
\[
 gzt=gX t_0+g(Xt_1+Ut_0^2)\Pi,\qquad
 \Delta(gzt)=\det(g)\Delta(z)t_0^3 .
\]
Choose $gX=(1,0)^t$ and multiply on the right by the inverse
of the first entry. Diagonal matrices give
\[
 (1,c\Pi)^t\longmapsto(1,ac\Pi)^t,\qquad a\in\mathbb F_4^\times .
\]
Thus $\Delta=0$ and $\Delta\ne0$ distinguish exactly two orbits.
The first is $\mathbf P^1(\mathbb F_4)$ and the total size is $4^2+4$.
At $n=m=2$ triangular lifting identifies the image of $J(0;(1,1))$
with the line stabiliser. Thus \eqref{counter} gives
$b_1(L)=\#(L\backslash\mathbf P^1(R))-1$ for $L=C_2,K$.
\[
 \begin{array}{c|c|c|c}
 L&\text{orbit sizes}&b_1(L)&\pd_{G_2}\omega^L\\\hline
 C_2&20&0&0\\
 K&5,\ 15&1&1
 \end{array}
\]
\end{exmp}

\Needspace{18\baselineskip}
\subsection{The first square of projective dimension two}
\begin{exmp}[The pair $(6,6)$]\label{squares}
By Theorem~\ref{dimension},
\[
 n\le m:\qquad P(n,m)\ge2\iff n\ge6+2(m-n).
\]
At a square jump $n=m=a(a+1)$, the rank in Lemma~\ref{onlyrank}
is $a^2$.
At $a=2$, equations \eqref{lastcolumn} and \eqref{multiplicity} give
\[
 \begin{aligned}
 \nu^{-1}\otimes [R_{4,2}\U_{2,3}]_{(2,2)}&\simeq\St_2,\\
 \sum_{i\ge0}\dim[\T_i^{6,6}(\U_{2,3})]_{(2,2,2)}z^i&=z+z^2 .
 \end{aligned}
\]
The multiplicity space is a line, whereas $\dim Y^{I_6}=5$.
Indeed, for $\lambda=(2,2,2)$ and $Y=\T_2^{6,6}(\U_{2,3})\simeq\U_{3,2}$,
the tableau basis \cite[Theorem 4.1]{Ram} gives
\[
 \dim Y^{I_6}=f^{(2,2,2)}=f^{(2,2,1)}
             =f^{(2,2)}+f^{(2,1,1)}=2+3,
\]
where $f^\eta$ counts standard tableaux of shape $\eta$.
For $S=\U_{2,3}$, \eqref{repS}, \eqref{paraeval} and
Young's rule give $B_{K_{\mathbf d}}\simeq S^{\oplus K_{\lambda,\mathbf d}}$.
In particular,
\[
 \begin{array}{c|ccc}
  \mathbf d &(1^6)&(2,2,2)&(6)\\ \hline
  K_{\lambda,\mathbf d}&5&1&0\\
  B_{K_{\mathbf d}}&S^{\oplus5}&S&0
 \end{array}
 \qquad (K_{\lambda,\lambda}=1,\ \lambda\not\unrhd(6)).
\]
For $\mathbf d=(d_1,\ldots,d_e)$, \eqref{cap} tests
\[
 i=1:\ e\ge2,\qquad
 i=2:\ \sum_j\min(d_j,2)=6\iff\max_j d_j\le2 .
\]
For the principal block Theorem~\ref{simultaneous} and
Corollary~\ref{globalinput} give
\[
 \begin{array}{cclcl}
  i&q&M_i&W_i&\{\lambda:[W_i]_\lambda\ne0\}\\ \hline
  1&4&\chi^{\times4}\times\one_2&
       \chi^{\times4}\times\St_2&\{\lambda\vdash6:\lambda\ne(6)\}\\
  2&0&\U_{2,3}&\U_{3,2}&\{(2,2,2)\}.
 \end{array}
\]
Thus $\ty(W_1)\subsetneq\ty(Z_1)$ whereas $\ty(W_2)=\ty(Z_2)$.
For a nonprincipal block take an irreducible $\rho$ on $D^\times$
outside $\ur$. Then
\[
 \mathfrak s=([\rho]^4,\ur^2),\qquad
 \T_1^{6,6}(\rho^{\times4}\times\one_2)
 \simeq\rho^{\times4}\times\St_2,\qquad
 e_{\mathfrak s}\T_2^{6,6}=0 .
\]
\end{exmp}

\Needspace{18\baselineskip}
\subsection{The highest functor}
\begin{exmp}[Nonadmissible coefficients]\label{infinite}
At a jump take $S=\U_{a,b}$, $U=\U_{a+1,b-1}$ and
$X=S^\vee\otimes L$, where $L=\C^{(\mathbb N)}$ is trivial.

\emph{Infinite multiplicity.} In the tensor--Hom step of
Lemma~\ref{transition}, replace $(Y^K)^*$ by $L$ and set $M=S\otimes L$.
By cyclicity of $S$ and Schur's lemma the canonical map
$\Hom_{G_n}(S,M)\otimes L^*\to\Hom_{G_n}(S\otimes L,M)$ becomes
\[
 L\otimes L^*\longrightarrow\End(L),\qquad
 y\otimes\ell\longmapsto(x\mapsto\ell(x)y).
\]
Its image consists of finite-rank maps and misses $\Id_L$.

\emph{Nonadmissible coefficients.} Schur's lemma and
\eqref{dualTor} in degree zero give
\[
 ((S\otimes S^\vee)_{G_n})^*\simeq\End_{G_n}(S)=\C,
 \qquad (S\otimes X)_{G_n}\simeq L.
\]
Compare the two functors using \eqref{mainext},
\[
 \Ext^a_{G_n}(\omega,X)_{\sm}\simeq L\otimes U^\vee,\qquad
 \Hom_{G_n}(S,X^\vee)^*\simeq L^{**}\supsetneq L .
\]
Indeed $\Hom_{G_n}(S,X^\vee)\simeq L^*=\C^\mathbb N$.
Let $\mathbf u=(1,1,\ldots)$ and let $\epsilon_i$ be the coordinate
vectors. Since $\mathbf u\notin L$, extend a functional on
$\C(\mathbf u+L)\subseteq L^*/L$ and pull back to obtain
\[
 F\in L^{**},\qquad F(\mathbf u)=1,\qquad F|_L=0 .
\]
If $F=\operatorname{ev}_x$ with $x\in L$, then
$x_i=F(\epsilon_i)=0$ for every $i$, a contradiction.
\end{exmp}

\keep
\begin{exmp}[Successive jumps]\label{successive}
Identify each target group with the next source group.
By Theorem~\ref{jump} and Schur's lemma,
\[
 \U_{2,3}\ \xrightarrow{\ \T_2^{6,6}\ }\ \U_{3,2}\
 \xrightarrow{\ \T_3^{6,4}\ }\ \St_4\
 \xrightarrow{\ \T_4^{4,0}\ }\ \one_0 .
\]
For $(6,4)$, $P=3$ and $w=(i-2)_+$. In \eqref{cap},
\[
 i=2:\ B_2=\varnothing,\qquad
 i=3:\ B_3=(1^4),\quad\sum_j\min(d_j,1)=\#\{j:d_j>0\}.
\]
Thus
\[
 \pd_{G_6}\omega_{6,4}^{K_{\mathbf d}}=
 \begin{cases}
 3&\mathbf d=(1^4),\\
 2&\text{otherwise}.
 \end{cases}
\]
\end{exmp}

\bigskip
\begingroup\small
\noindent\textbf{Acknowledgements and use of AI.}
OpenAI GPT-6 in \href{https://openai.com/codex/}{Codex} was used
to propose statements, develop and review arguments, locate references,
and draft and revise the text. Lean 4 checked selected algebraic and
combinatorial steps, including the order of elimination, the
Bernstein relation, the extension of finite Hecke intertwiners
and the dual maps between levels. It also checked the evaluation maps
for permutation modules and regular actions. Separate computations
checked Hecke matrices, flag
counts and examples over a quaternion order. These checks do not
constitute a formal proof of the representation-theoretic results.
\ifx\AuthorReview\empty
Author verification of the arguments, priority and permissions for the
source materials is pending.
\else\AuthorReview\fi
\ifx\AuthorFunding\empty\else\par\smallskip\noindent
\textbf{Funding.} \AuthorFunding\fi
\par\smallskip\noindent\textbf{Competing interests.}
\ifx\AuthorInterests\empty
Rui Chen got a similar main theorem \ref{dimension} from GPT
\else\AuthorInterests\fi
\endgroup

\Needspace{12\baselineskip}

\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus .5pt}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{APS}
J.~D.~Adams, D.~Prasad and G.~Savin,
Euler--Poincar\'e characteristic for the oscillator representation,
in \emph{Representation Theory, Number Theory, and Invariant Theory}
(eds. J.~Cogdell, J.-L.~Kim and C.-B.~Zhu),
Progr. Math. \textbf{323} (Birkh\"auser, Cham, 2017), 1--22.
\bibitem{BS}
P.~Baki\'c and G.~Savin,
The Gelfand--Graev representation of classical groups in terms of Hecke algebras,
\emph{Canad. J. Math.} \textbf{75} (2023), 1343--1368.
\bibitem{Ber}
J.~N.~Bernstein, Le \guillemotleft\,centre\,\guillemotright{} de Bernstein,
in \emph{Repr\'esentations des groupes r\'eductifs sur un corps local}
(ed. P.~Deligne), Travaux en Cours (Hermann, Paris, 1984), 1--32.
\bibitem{BZ}
I.~N.~Bernstein and A.~V.~Zelevinsky,
Induced representations of reductive $p$-adic groups. I,
\emph{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{10} (1977), 441--472.
\bibitem{Bor}
A.~Borel, Admissible representations of a semi-simple group over a
local field with vectors fixed under an Iwahori subgroup,
\emph{Invent. Math.} \textbf{35} (1976), 233--259.
\bibitem{BK}
C.~J.~Bushnell and P.~C.~Kutzko,
Smooth representations of reductive $p$-adic groups: structure theory via types,
\emph{Proc. London Math. Soc.} (3) \textbf{77} (1998), 582--634.
\bibitem{Cas81}
W.~Casselman, A new non-unitarity argument for $p$-adic representations,
\emph{J. Fac. Sci. Univ. Tokyo Sect. IA Math.} \textbf{28} (1981), 907--928.
\bibitem{Cas}
W.~Casselman, \emph{Introduction to the Theory of Admissible
Representations of $p$-adic Reductive Groups},
\href{https://www.math.utah.edu/~ptrapa/math-library/casselman/casselman-p-adic-book.pdf}{lecture notes, 1 May 1995}.
\bibitem{CS}
K.~Y.~Chan and G.~Savin,
Bernstein--Zelevinsky derivatives: a Hecke algebra approach,
\emph{Int. Math. Res. Not. IMRN} (2019), no.~3, 731--760.
\bibitem{CL}
R.~Chen, Y.~Li, X.~Long, C.~Tang and J.~Zou,
Godement--Jacquet $L$-function and homological theta lifting,
preprint (2025), \arx{2507.07531}.
\bibitem{Dro}
J.~Droschl, Higher theta lifts via BGG resolutions,
preprint (2026), \arx{2611.07090}.
\bibitem{Fan}
X.~Fan, Generalized Whittaker models and the homological dimension of
type II theta lifting, preprint (2026),
\href{https://hexagonmath.org/2612.12366v1}{Hexagon 2612.12366v1}.
\bibitem{FSX}
Y.~Fang, B.~Sun and H.~Xue,
Godement--Jacquet $L$-functions and full theta lifts,
\emph{Math. Z.} \textbf{289} (2018), 593--604.
\bibitem{FP}
D.~Fr\u{a}\c{t}il\u{a} and D.~Prasad,
Homological duality for covering groups of reductive $p$-adic groups,
\emph{Pure Appl. Math. Q.} \textbf{18} (2022), 1867--1950.
\bibitem{GJ}
R.~Godement and H.~Jacquet, \emph{Zeta Functions of Simple Algebras},
Lecture Notes in Math. \textbf{260} (Springer-Verlag, Berlin, 1972).
\bibitem{HS}
J.~Hong and B.~Sun, Generalized semi-invariant distributions on $p$-adic spaces,
\emph{Math. Ann.} \textbf{367} (2017), 1727--1776.
\bibitem{Howe}
R.~Howe, $\theta$-series and invariant theory,
in \emph{Automorphic Forms, Representations and $L$-Functions}, Part 1
(eds. A.~Borel and W.~Casselman),
Proc. Sympos. Pure Math. \textbf{33} (Amer. Math. Soc., Providence, RI, 1979),
275--285.
\bibitem{IM}
N.~Iwahori and H.~Matsumoto, On some Bruhat decomposition and the
structure of the Hecke rings of $p$-adic Chevalley groups,
\emph{Inst. Hautes \'Etudes Sci. Publ. Math.} \textbf{25} (1965), 5--48.
\bibitem{JV}
J.~Janopaul-Naylor and C.~R.~Vinroot,
Kostka multiplicity one for multipartitions,
\emph{Australas. J. Combin.} \textbf{68} (2017), 153--185.
\bibitem{Kud}
S.~S.~Kudla, On the local theta-correspondence,
\emph{Invent. Math.} \textbf{83} (1986), 229--255.
\bibitem{Lus}
G.~Lusztig, Affine Hecke algebras and their graded version,
\emph{J. Amer. Math. Soc.} \textbf{2} (1989), 599--635.
\bibitem{Mac}
I.~G.~Macdonald, \emph{Symmetric Functions and Hall Polynomials},
2nd ed., Oxford Math. Monogr. (Clarendon Press, Oxford, 1995).
\bibitem{Min}
A.~M\'inguez, Correspondance de Howe explicite: paires duales de type II,
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) \textbf{41} (2008), 717--741.
\bibitem{MS}
A.~M\'inguez and V.~S\'echerre,
Repr\'esentations lisses modulo $\ell$ de $\GL_m(D)$,
\emph{Duke Math. J.} \textbf{163} (2014), 795--887.
\bibitem{MSu}
A.~M\'inguez and V.~S\'echerre,
Unramified $\ell$-modular representations of $\GL_n(F)$ and its inner forms,
\emph{Int. Math. Res. Not. IMRN} (2014), no.~8, 2090--2118.
\bibitem{MVW}
C.~M\oe glin, M.-F.~Vign\'eras and J.-L.~Waldspurger,
\emph{Correspondances de Howe sur un corps $p$-adique},
Lecture Notes in Math. \textbf{1291} (Springer-Verlag, Berlin, 1987).
\bibitem{MT}
G.~Moss and J.~Trias,
Towards a theta correspondence in families for type II dual pairs,
\emph{Amer. J. Math.}, to appear, \arx{2312.12031}.
\bibitem{NS}
S.~Nadimpalli and M.~Sheth,
On the integrality of locally algebraic representations of $\GL_2(D)$,
\emph{J. Number Theory} \textbf{257} (2024), 124--145.
\bibitem{NP}
M.~Nori and D.~Prasad, On a duality theorem of Schneider--Stuhler,
\emph{J. Reine Angew. Math.} \textbf{762} (2020), 261--280.
\bibitem{Orl}
S.~Orlik, On extensions of generalized Steinberg representations,
\emph{J. Algebra} \textbf{293} (2005), 611--630.
\bibitem{Ram}
A.~Ram, Skew shape representations are irreducible,
in \emph{Combinatorial and Geometric Representation Theory}
(eds. S.-J.~Kang and K.-H.~Lee),
Contemp. Math. \textbf{325} (Amer. Math. Soc., Providence, RI, 2003),
161--189.
\bibitem{Ren}
D.~Renard, \emph{Repr\'esentations des groupes r\'eductifs $p$-adiques},
Cours Sp\'ec. \textbf{17} (Soc. Math. France, Paris, 2010).
\bibitem{Ros}
S.~Rostami, The Bernstein presentation for general connected reductive groups,
\emph{J. Lond. Math. Soc.} (2) \textbf{91} (2015), 514--536.
\bibitem{ScSt}
P.~Schneider and U.~Stuhler, Representation theory and sheaves on the
Bruhat--Tits building,
\emph{Inst. Hautes \'Etudes Sci. Publ. Math.} \textbf{85} (1997), 97--191.
\bibitem{SS}
V.~S\'echerre and S.~Stevens,
Smooth representations of $\GL_m(D)$ VI: semisimple types,
\emph{Int. Math. Res. Not. IMRN} (2012), no.~13, 2994--3039.
\bibitem{Sil}
A.~J.~Silberger, The Langlands quotient theorem for $p$-adic groups,
\emph{Math. Ann.} \textbf{236} (1978), 95--104.
\bibitem{SW}
D.~Sprehn and N.~Wahl,
Forms over fields and Witt's lemma,
\emph{Math. Scand.} \textbf{126} (2020), 401--423.
\bibitem{Tad}
M.~Tadi\'c, Induced representations of $\GL(n,A)$ for $p$-adic division algebras $A$,
\emph{J. Reine Angew. Math.} \textbf{405} (1990), 48--77.
\bibitem{Wat}
T.~Watanabe, The local theta correspondence of irreducible type $2$
dual reductive pairs, \emph{Tohoku Math. J.} (2) \textbf{47} (1995), 521--540.
\bibitem{Weil}
A.~Weil, Sur certains groupes d'op\'erateurs unitaires,
\emph{Acta Math.} \textbf{111} (1964), 143--211.
\bibitem{Wu}
K.~Wu, On irreducibility and multiplicity one property for
non-Archimedean type-II theta lifting,
preprint (2026), \arx{2609.39683}.
\bibitem{Xue18}
H.~Xue, Homogeneous distributions on finite dimensional vector spaces,
\emph{J. Lie Theory} \textbf{28} (2018), 33--41.
\bibitem{Xue}
H.~Xue, Full theta lifting for type II reductive dual pairs,
\emph{J. Algebra} \textbf{695} (2026), 384--408.
\bibitem{Zel}
A.~V.~Zelevinsky,
Induced representations of reductive $p$-adic groups. II.
On irreducible representations of $\GL(n)$,
\emph{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{13} (1980), 165--210.
\end{thebibliography}
\endgroup
\end{document}